%% file: main.tex
\documentclass[11pt]{article}
\usepackage{mypaper}

\DeclareMathOperator{\mr}{minrank}
\DeclareMathOperator{\nz}{nz}
\newcommand{\cov}{\kappa}
\newcommand{\best}{\Lambda_{\F}}
\newcommand{\supp}{\mathcal S}
\newcommand{\traces}{\mathcal T}

\title{Sharp Minrank Bounds for\\Random Graphs over All Fields}
\author{Karthik Gajulapalli\\{\small University of Central Florida}}
\date{\small Preliminary version \quad 25 December 2026}
\hypersetup{pdftitle={Sharp Minrank Bounds for Random Graphs over All Fields},
            pdfauthor={Karthik Gajulapalli}}

\begin{document}
\maketitle

\begin{abstract}
For $G=G(n,p)$ with fixed $0<p<1$, put $L=\log_{1/p}n$.
We prove that with high probability, simultaneously for every
field $\F$ and every nonempty set of vertices $U$,
\[
             \mr_{\F}(G[U])\ \ge\ (1-o(1))\,\frac{|U|}{2L}.
\]
This bound is sharp on a largest clique and on the whole graph.
It gives $\mr_{\F}(G)\sim\chi(\bar G)\sim n/(2L)$, answering a question of
Alon, Balla, Gishboliner, Mond and Mousset on real minrank at
density $1/2$. It also determines the leading constant for real
orthogonal dimension.

In scalar linear index coding, one sum serves a largest clique of
$\omega(G)$ receivers. Can $r$ transmissions serve even $r\omega(G)+1$
receivers if the sender chooses the group after seeing $G$?
With high probability the answer is no for
\[
\begin{aligned}
  r&\le c_p n/L^{7/2} &&\text{simultaneously over all fields},\\
  r&\le c_{p,\F}n/L^{3/2} &&\text{for each fixed finite field $\F$}.
\end{aligned}
\]
Here $c_p$ and $c_{p,\F}$ are positive constants.

Now let $p$ vary with $\log(1/p)=o(\log n)$ and $n(1-p)\to\infty$.
With high probability the best rate over all groups, fields and code
lengths is asymptotic to $\omega(G)\sim 2\log(n(1-p))/\log(1/p)$.
For instance, at $p=1-(\log n)/n$ the minrank of the whole graph
is asymptotic to $\log n/(2\log\log n)$.
Over a fixed finite field the gain over $\omega(G)$ is at most
a constant for fixed $p$ and at most $1+o(1)$ when $p\to0$ in this range.

Optimizing over receiver sets gives a distribution on common row
and column bases with uniform inclusion probabilities. Two further
bases let us count supports across all fields. To detect one extra
receiver we count how often a vertex needs a second representative.
In a counterexample of least rank, nearly maximum cliques would have to
share more neighbors than the random graph allows.
\end{abstract}

\vfill
\noindent\begin{minipage}{\textwidth}
\small
\noindent\rule{\linewidth}{0.4pt}\par
\vspace{4pt}
\noindent\textbf{AI Provenance}\par
\vspace{3pt}
\setlength{\parindent}{0pt}
\setlength{\parskip}{4pt}
The mathematical arguments in this paper were developed through extensive dialogue between the authors and AI systems, primarily OpenAI Codex Astra 6.3. OpenAI Codex and Claude also drafted the manuscript, incorporating the authors’ feedback and suggestions over many rounds of revision.

The present version is preliminary. Human review is ongoing, and we plan to prepare a more polished version once that review is complete.
\end{minipage}

\mytableofcontents

\input{introduction}
\input{representatives}
\input{fields}
\input{dense}
\input{exact}
\input{consequences}

\appendix
\input{rounding}
\input{coloring}

\bibliographystyle{alpha}
\bibliography{refs}
\end{document}

%% file: introduction.tex
\section{Introduction}

Three receivers each want one message and know the other two. Sending
the sum serves all three. More generally, put an edge between two
receivers when each knows the other's message, and suppose that all
side information is mutual. One sum serves a clique.

Now let the sender see the graph, pick \emph{any} nonempty group of
receivers, choose a field and send linear combinations of their
messages. The score is the number of receivers served per transmission.
With one transmission the best score is the size $\omega$ of a
largest clique. Can ten transmissions serve $10\omega+1$ receivers?

Suppose each pair is an edge independently with probability $1/2$.
With high probability the answer is no. The same answer holds for
every number of transmissions up to a constant times
$n/(\log n)^{7/2}$, even over a field chosen after seeing the graph.
For binary linear codes the range extends to a constant times
$n/(\log n)^{3/2}$.

What if the sender can use as many transmissions as desired?
The best rate is then $(2+o(1))\log_2 n$. Two very different choices
achieve this rate to first order. The sender can serve a largest clique with one sum,
or serve \emph{everyone} by partitioning the graph into cliques and
sending one sum per part. We prove a single lower bound on the cost
of every group that is sharp at both extremes.

\subsection{Choosing the receivers}

Let $G$ be a simple undirected graph on $[n]$. A matrix $M$ over a field
$\F$ \emph{fits} $G$ if $M_{ii}\ne0$ for all $i$ and $M_{ij}=0$ whenever
$i\ne j$ and $\{i,j\}$ is a nonedge. The two entries allowed by an edge
can be different, and either or both can vanish. Define
\[
  \mr_{\F}(G)=\min_{M\text{ fits }G}\rank_{\F}M,\qquad
  \best(G)=\max_{\varnothing\ne U\subseteq[n]}
             \frac{|U|}{\mr_{\F}(G[U])}.
\]
Minrank comes from Haemers' work on Shannon capacity~\cite{Haemers79,Haemers81}.
Its coding interpretation is due in the binary case to Bar-Yossef,
Birk, Jayram and Kol~\cite{BBJK}. In the ratio above, the numerator
counts receivers and the denominator is the minimum length of a scalar
linear index code for them, measured in field symbols. Each chosen
receiver wants one symbol and knows the symbols of its neighbors in $G[U]$.

To see the equivalence, send a basis of the rows of a fitting matrix
applied to the message vector $x$. Receiver $i$ can form row $i$ applied
to $x$, subtract the terms it knows and divide by $M_{ii}$. Conversely,
suppose the broadcast $Ax$ suffices. If $Ax=0$ and $x$ vanishes on
the neighbors of $i$, then $x_i=0$, since the receiver cannot distinguish
$x$ from zero. Hence the coordinate functional $e_i$ belongs to the span
of the rows of $A$ and the known coordinate functionals. Moving the latter
to the other side gives a fitting row in the row space of $A$. This
argument works over every field, even with arbitrary decoding.

Write $\omega(G)$ for the clique number and $\cov(G)=\chi(\bar G)$ for
the minimum number of cliques covering the vertices. A cover can be
made a partition by assigning each vertex to just one of its cliques.
A rank-one matrix with nonzero diagonal has no zero entry, so the groups
served in one transmission are exactly the cliques. The average size of
a part in a minimum partition is $n/\cov(G)$. Thus
\begin{equation}\label{eq:two-routes}
\begin{aligned}
 \frac n{\cov(G)} &\le \omega(G) &&\le \best(G),\\
 \frac n{\cov(G)} &\le \frac n{\mr_{\F}(G)} &&\le \best(G).
\end{aligned}
\end{equation}
The first line compares one transmission with many. The second
compares serving everyone with choosing the group. We will show
that the two endpoints agree to first order.

\subsection{How much could the choice be worth?}

Consider first a clique of size $s$ and $n-s$ isolated vertices.
The best group gets rate $s$, whereas serving everyone takes $n-s+1$
transmissions. Indeed, every fitting matrix has a separate nonzero
diagonal block for each isolated vertex. At $s=\lfloor\sqrt n\rfloor$
the rate for the whole graph tends to one. A lower bound on the rank
needed for the whole graph alone can miss a very efficient group.

Even a largest clique can be a poor benchmark. Extending a construction
of Alon~\cite{AlonUnion}, Lubetzky and Stav~\cite[Proposition~2.2 and
Section~3.1, arXiv version]{LS} give graphs $H$ on $n$ vertices with
\[
   \mr_{\F_2}(H)\le n^{o(1)},\qquad
   \mr_{\F_3}(\bar H)\le n^{o(1)}.
\]
We can deduce a separation for the best group, even though the group
itself may depend on the field. Over a single field, the entrywise
product of fitting matrices for a graph and its complement is invertible
diagonal. Its rank is at most the product of the two ranks, by expanding
both matrices into rank-one summands~\cite[Claim~2.5, arXiv version]{LS}.
For every nonempty $U$, restricting a fitting matrix of $\bar H$ to $U$
therefore gives
\[
     |U|\le\mr_{\F}(H[U])\,\mr_{\F}(\bar H).
\]
Consequently
\[
   \Lambda_{\F_2}(H)\ge n^{1-o(1)},\qquad
   \omega(H)\le\Lambda_{\F_3}(H)
       \le\mr_{\F_3}(\bar H)\le n^{o(1)}.
\]
Thus a binary code can beat one transmission by a factor of
$n^{1-o(1)}$. Switching from ternary to binary can yield the same
gain even when both senders may choose their receivers.

\paragraph{Earlier bounds.}
Lubetzky and Stav~\cite{LS} asked about the length of an index code
for a random graph. We study scalar linear codes. At fixed density,
Haviv and Langberg~\cite{HL} proved a lower bound of $\Omega(\sqrt n)$
over a fixed finite field. Golovnev, Regev and Weinstein~\cite{GRW} introduced a sparse-basis
argument for random minrank over finite fields in the independent-arc
model. Alon, Balla, Gishboliner, Mond and Mousset~\cite{ABGMM} obtained
bounds over arbitrary fields. At fixed density their lower bound for
the whole graph is of order $n/\log n$, even simultaneously over
all fields \cite[Theorem~5.1]{ABGMM}. They asked whether
$\mr_{\R}(G)$ is asymptotic to $\chi(\bar G)$ for
$G=G(n,1/2)$ \cite[Section~5]{ABGMM}.

An order bound for all induced subgraphs is already implicit in the
proof of \cite[Section~3]{ABGMM}. If one starts their extraction
with a matrix on any offending subset, the extracted submatrix still
has labels in $[n]$, and their count already includes those labels.
Khanna, Padaki, Singal and Waingarten~\cite[Theorem~7, arXiv version]{KPSW}
give an explicit bound for a random directed graph on $[n]$ with
independent arcs of probability $s\ge 1/n$. For a field specified
in advance they prove, with high probability, a lower bound of order
$|U|\log(1/s)/\log n$ on minrank for every induced subgraph on $U$.
Take $s=\sqrt p$ and keep an undirected edge when both arcs occur.
Every matrix fitting the resulting undirected graph also fits the
directed graph on the same vertices. This transfers the order bound
to our model. The issue is the constant. At $p=1/2$ we must charge
each receiver $(1-o(1))/(2\log_2 n)$ transmissions to match the
clique partition, even if the sender chooses the field and group
after seeing the graph.

\paragraph{Why ask for more?}
To bound the minrank of the whole graph it might seem wasteful to
consider every possible group. But a most efficient group $V$ gives
us an inequality we have no reason to expect for the whole graph.
Every nonempty $S\subseteq V$ must pay at least its share of the cost,
\[
     \mr_{\F}(G[S])\ \ge\ \frac{|S|}{|V|}\,\mr_{\F}(G[V]).
\]
Otherwise the sender would keep just $S$. Applied to an optimal
matrix on $V$, this inequality lets us choose the \emph{same}
representatives for rows and columns, with each vertex equally likely
to be chosen. In a union of equal cliques we would simply pick one
vertex from each clique. The representatives play this role even when
we cannot see a partition.

This choice lets us count each required edge once for its two
endpoints. Two more changes of basis keep track of cancellations
when the field is arbitrary. When almost every pair is an edge,
we count how the required pairs meet a sample of missing edges.
These steps give the sharp leading constant. To rule out even one
extra receiver, we ask how many vertices need a second representative.

\section{Main results}

Write $G(n,p)$ for the graph in which each unordered pair is present
independently with probability $p$. All unmarked logarithms are natural.
An event holds with high probability if its probability tends to one as
$n\to\infty$. Subscripts on $O$ indicate allowed dependence of constants.
In simultaneous assertions the error bounds are independent of the field.

\begin{maintheorem}[Minrank on every group]\label{thm:main}
Fix $0<p<1$ and put $L=\log_{1/p}n$. With high probability
$G=G(n,p)$ satisfies, simultaneously for all fields $\F$ and all
nonempty $U\subseteq[n]$,
\begin{equation}\label{eq:price}
  \mr_{\F}(G[U])\ge(1-o(1))\frac{|U|}{n}\,\cov(G)
                 =(1-o(1))\frac{|U|}{2L}.
\end{equation}
More precisely, on the same event,
\[
 \frac n{\cov(G)}\le \omega(G)\le \best(G)
      \le 2L+2\log_{1/p}L+O_p(1),
 \qquad
 \frac n{\cov(G)}=2L-2\log_{1/p}L+O_p(1).
\]
In particular, $\best(G)\sim\omega(G)$ and
$\mr_{\F}(G)\sim\chi(\bar G)\sim n/(2L)$.
\end{maintheorem}

Equation~\eqref{eq:price} charges each group its share of the cost
of a clique partition, up to a vanishing relative error.
For a maximum clique the left side is one. For $U=[n]$ we get
the whole-graph minrank asymptotic asked for in the real case
at $p=1/2$ by Alon et al.~\cite[Section~5]{ABGMM}.
\Cref{tab:gains} compares these conclusions with the graphs in
the introduction.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
Gain & Graphs $H$ above & $G(n,p)$ with high probability\\
\midrule
$\cov(G)/\min_{\F}\mr_{\F}(G)$ & $n^{1-o(1)}$ & $1+o(1)$\\
$\max_{\F}\best(G)/\omega(G)$ & $n^{1-o(1)}$ & $1+o(1)$\\
$\Lambda_{\F_2}(G)/\Lambda_{\F_3}(G)$ & $n^{1-o(1)}$ & $1+o(1)$\\
\bottomrule
\end{tabular}
\caption{The rows measure the gain over a clique partition for the whole
graph, the gain over one transmission for a chosen group, and the gain
from using binary in place of ternary symbols. The density $p$ is fixed.}
\label{tab:gains}
\end{table}

It matters that we compare every group to the largest clique of the
\emph{host}. We cannot replace $\omega(G)$ by $\omega(G[U])$ in the
bound for a group $U$. Fix one of the graphs $H$ above with
$|V(H)|/\mr_{\F_2}(H)>2\omega(H)$. Each disjoint block of $|V(H)|$
vertices induces a prescribed copy of $H$ with the same positive
probability, independently across blocks. With high probability at
least one does. That group beats its own largest clique by a factor
of two.

\paragraph{Can ten transmissions serve one extra receiver?}
The error in \cref{thm:main} could hide a gain of one receiver,
even for ten transmissions. The next result rules out any gain
for a range of code lengths that grows almost linearly with $n$.

\begin{maintheorem}[Exact bound for shorter codes]\label{thm:exact}
Fix $0<p<1$, put $L=\log_{1/p}n$ and let $G=G(n,p)$.
For a nonempty group $U$ write $r=\mr_{\F}(G[U])$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=3pt]
\item There is a constant $c_p>0$ such that with high probability,
simultaneously for all fields $\F$ and all groups $U$,
\[
       r\le c_p n/L^{7/2}\quad\Longrightarrow\quad |U|\le r\,\omega(G).
\]
\item For each fixed finite field $\F$ there is a constant $c_{p,\F}>0$
such that with high probability, simultaneously for all groups $U$,
\[
       r\le c_{p,\F} n/L^{3/2}\quad\Longrightarrow\quad |U|\le r\,\omega(G).
\]
\end{enumerate}
\end{maintheorem}

The same inequalities hold if $r$ is the number of transmissions
of any scalar linear code, since its length is at least the minrank.
The best rate under either budget is exactly $\omega(G)$, attained
by one sum. This makes no assertion that every length $r$ can serve
$r\omega(G)$ receivers.

For example, at $p=1/2$ no binary linear code of length
$r=\lfloor n/(\log_2 n)^2\rfloor$ can serve $r\omega(G)+1$ receivers
with high probability. The cutoff in part~(ii) is within a factor
of order $\sqrt L$ of the number of transmissions needed to serve
everyone. Part~(i) covers every $r\le n^{1-\varepsilon}$ for any
fixed $0<\varepsilon<1$.

For $r=2$, the bound holds for every graph. Peeters~\cite[Section~2.2]{Peeters}
showed that a graph of minrank at most two can be partitioned into
at most two cliques. For general $r$ a necessary condition is that
$\bar G[U]$ contain no clique of size $r+1$, since such vertices
would force an invertible diagonal submatrix. Bohman, Michelen and
Mubayi~\cite[Theorem~1]{BMM} studied the largest such set in
$G(n,1/2)$. Their result shows why this necessary condition alone
cannot prove \cref{thm:exact}. Even for fixed $r\ge2$, along some
subsequences it allows $r\omega(G)+1$ vertices with high probability.
We give the comparison in \cref{sec:exact}.

\paragraph{How much can a longer code save?}
\begin{maintheorem}[Fixed finite field]\label{thm:finite}
Fix $0<p<1$ and a finite field $\F$. Put $L=\log_{1/p}n$.
With high probability $G=G(n,p)$ satisfies
\[
  \best(G)=\frac n{\cov(G)}+O_{p,\F}(1).
\]
Consequently $\best(G)=\omega(G)+O_{p,\F}(1)$ and
\[
   \frac{n}{\mr_{\F}(G)}
     =2L-2\log_{1/p}L+O_{p,\F}(1).
\]
\end{maintheorem}

Here the loss from serving everyone by a clique partition is only a
bounded number of messages per transmission. For the whole graph this
means that a scalar linear code can save at most $O_{p,\F}(n/\log^2 n)$
transmissions. Indeed, both rates are of order $\log n$, so their
reciprocals differ by $O_{p,\F}(1/\log^2 n)$.

\subsection{How far can the density vary?}

At $p=1/\log n$ a vertex knows a vanishing fraction of the messages.
The best group can still serve about $2\log n/\log\log n$ receivers
per transmission. In this example we can locate the rate to within
a constant even if the field is chosen after seeing the graph.

At the opposite extreme, take $p=1-(\log n)/n$. A receiver lacks
only about $\log n$ other messages on average. The earlier minrank
lower bound $\Omega(n\log(1/p)/\log n)$ gives only a constant here.
The correct answer grows as $\log n/(2\log\log n)$. This is an
instance of the gap for $1\ll n(1-p)=n^{o(1)}$ identified in
\cite[Section~5]{ABGMM}.

\begin{maintheorem}[Varying density]\label{thm:dense}
Let $0<p=p(n)<1$, $a=\log(1/p)$, $d=n(1-p)$ and $x=\log d$.
Suppose $a=o(\log n)$ and $d\to\infty$.
With high probability $G=G(n,p)$ satisfies, simultaneously over all fields,
\[
 \frac{n}{\cov(G)}\sim\omega(G)\sim\best(G)\sim\frac{2x}{a},
 \qquad
 \mr_{\F}(G)\sim\cov(G)\sim\frac{na}{2x}.
\]
More precisely, on the same event,
\begin{align*}
 a\,n/\cov(G)&=2x-2\log x+O(1+a),\\
 a\best(G)&\le 2x+2\log x+O(1+a).
\end{align*}
For each fixed finite field $\F$, with high probability
\[
 a\best(G)=2x-2\log x+O_{\F}(1+a).
\]
\end{maintheorem}

For $p\le 1/2$ the hypothesis on $a$ says precisely that
$L=\log_{1/p}n$ tends to infinity, however slowly. Here
$x=\log n+O(1)$ and $\log x=\log L+\log a+o(1)$.
Since $|\log a|/a$ is bounded, we get
\[
 2L-2\log_{1/p}L-O(1)
     \le n/\cov(G)\le\best(G)\le 2L+2\log_{1/p}L+O(1).
\]
For a fixed finite field the upper bound improves to
$2L-2\log_{1/p}L+O_{\F}(1)$. When $p=(\log n)^{-\alpha}$ for
fixed $\alpha>0$, the correction is bounded. In this case every
rate in \eqref{eq:two-routes} is $2\log n/(\alpha\log\log n)+O_\alpha(1)$.

For a fixed finite field, the comparison with one clique gets
particularly sharp as $p$ tends to zero. There is no restriction
on the number of transmissions in the next theorem.

\begin{maintheorem}[Additive bound for sparse graphs]\label{thm:sparse}
Suppose $p\to0$ and $a=\log(1/p)=o(\log n)$. For each fixed finite
field $\F$, with high probability
\[
    0\le\best(G)-\omega(G)\le 1+O_{\F}(1/a).
\]
\end{maintheorem}

The equivalence $n/\cov(G)\sim\omega(G)$ fails at some polynomially
small densities, even when the average degree diverges. At $p=n^{-3/4}$ the number of
triangles has mean $\mu=\Theta(n^{3/4})$ and variance at most
$\mu+O(n^4p^5)$, since distinct triangles are independent unless
they share an edge. With high probability there is a triangle, but
only $o(n)$ vertices lie in triangles. Thus $\omega(G)\ge3$, while
all but $o(n)$ vertices in any clique partition belong to parts of
size at most two. In particular $n/\cov(G)\le2+o(1)$.

\subsection{Consequences for coding and coloring}

\paragraph{Why the bound on every group matters.}
On a five-cycle a clique partition needs three parts. Taking every
edge with weight $1/2$ covers every vertex at total cost $5/2$.
Hu, Tamo and Shayevitz~\cite{HTS} allow fractional covers by arbitrary
groups, each charged its minrank over a finite field of its choice.
A whole-graph bound alone says little about the cost of smaller groups.
Throughout the density range of \cref{thm:dense}, the bound
$\best(G)\sim n/\cov(G)$ gives
\[
   \mr_{\F}(G[U])\ge (1-o(1))\,\frac{|U|}{n}\,\cov(G)
           =(1-o(1))\,\frac{a|U|}{2x}
\]
simultaneously for all nonempty groups and all fields. Summing with
the weights of the cover charges each receiver at least
$(1-o(1))\cov(G)/n$. Even with overlaps and different fields the
optimum is $(1+o(1))\cov(G)$.
See \cref{cor:covering}.

\begin{maincorollary}[Orthogonality and rank-one quantum coloring]\label{cor:quantum}
Let $G$ be as in \cref{thm:dense}. Write $d_{\R}(G)$ for the least
dimension of a real unit-vector representation with orthogonality
on nonedges. Let $\xi(H)$ be the least dimension for complex unit vectors
orthogonal on edges of $H$, and write $\chi_q^{(1)}(H)$ for its rank-one quantum
chromatic number. With high probability
\[
  d_{\R}(G)\sim \xi(\bar G)\sim \chi_q^{(1)}(\bar G)
        \sim \chi(\bar G).
\]
\end{maincorollary}

Knuth~\cite[Problem~P3]{Knuth} asked for the typical orthogonal
dimension. Alon et al.~\cite[Theorem~4.1]{ABGMM} determined its order
at fixed density. The leading constant answers Alon's question at
density $1/2$~\cite{AlonOW}. We obtain the rank-one asymptotic
proposed by Cameron et al.~\cite[Section~7]{CMNSW}. Their conjecture
on unrestricted quantum coloring remains open here.
Our bound also applies when the graph being colored is sparse.
For example, at edge probability $(\log n)/n$ its rank-one quantum
chromatic number is asymptotic to $\log n/(2\log\log n)$.

\section{Proof overview}\label{sec:overview}

A clique partition is easy to count because each vertex need only
name its part. Our aim is to describe the most efficient group of
receivers and its required edges at essentially the same cost.

\subsection{Why the denominator contains a factor of two}

Suppose all cliques in a partition have size $k$ and $k$ divides $n$.
There are at most $(n/k)^n$ assignments to the labeled parts. Each
valid partition needs $n(k-1)/2$ edges. By a union bound, the probability
of such a partition is at most
\[
        \left(\frac{n}{k}p^{(k-1)/2}\right)^n.
\]
The factor $1/2$ comes from counting each edge once for its two endpoints.
For fixed $p$, the base crosses one at $k=2L-2\log_{1/p}L+O_p(1)$.
We want to recover this threshold for a group of arbitrary size with
no visible partition.

\paragraph{What goes wrong with separate bases?}
Consider a single all-ones block of size $k$. Any row is a row basis
and any column is a column basis. If we take row $i$ and column $j$
with $i\ne j$, their off-diagonal entries touch $2k-3$ unordered pairs.
If we use $i$ twice, they touch just $k-1$. For two triangles, separate
choices can expose all six edges. One representative per triangle
exposes four and determines the rest. Even on the examples we want
to match, counting positions for separate choices can nearly double
the number of pairs to record.

\paragraph{Why let the sender choose?}
Take a group attaining $\best(G)$ and an optimal fitting matrix for it.
No subset has a better rate. This simple fact supplies exactly the
rank inequalities needed to choose a common row and column basis in
which every index has the same inclusion probability. For a clique
partition into parts of size $k$ this amounts to choosing one vertex
uniformly in each part.

Call a pair \emph{occupied} if at least one of the two corresponding
off-diagonal entries is nonzero. If the rate is at least $k$, the inclusion probability is at most
$1/k$. For $w$ occupied unordered pairs, some basis therefore touches
at most $b=\lfloor2w/k\rfloor$ pairs. Each vertex outside the basis
appears in one of these pairs. Recording them tells us \emph{which
group the sender chose}. At fixed density and $k$ of order $\log n$
we will count at most $(Cn/k)^b$ records, including the basis labels.
Since the graph must contain at least
$kb/2$ required edges, this recovers the clique calculation with $b$
in place of $n$, up to the cost of describing the coefficients.

\subsection{What can the coefficients hide?}

Over the binary field we can record which directions are occupied on
each incident pair and recover the matrix. Over the reals, even a
four-vertex example shows what is missing. Consider
\[
 B(t)=
 \begin{pmatrix}
  1&0&1&1\\
  0&1&1&t\\
  1&1&2&1+t\\
  1&-1&0&1-t
 \end{pmatrix}.
\]
The last two rows are the sum and difference of the first two.
Indices $1,2$ are a common basis. At $t=-1$ and $t=2$ the diagonal
is nonzero and the zero pattern incident to the basis is identical.
Yet the pair $\{3,4\}$ is absent at $-1$ and present at $2$.
The missing information is whether $1+t$ cancels.

The difficulty is to count which cancellations can occur. Inverting
the matrix on the common basis $I$ would introduce high degrees in
the variables we use to describe the rows and columns at $I$.
Choose an additional row basis $J$ and column basis $K$. Solving for
the two sets of coordinates separately gives
\[
  B_{ij}=B[i,I]\,P^{-1} R Q^{-1} B[I,j],
  \qquad P=B[J,I],\quad Q=B[I,K],\quad R=B[J,K].
\]
We can choose the bases so that $P,Q,R$ together have only $O(b/k)$
nonzeros. Treating their entries separately leaves just two linear
factors in the original variables, as \cref{tab:cost} shows.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
Data & Number of entries & Role in an entry test\\
\midrule
Rows and columns at representatives & At most $2b$ free values & Two linear factors\\
Three intersections of bases & $O(b/k)$ free values & Coefficients of the systems\\
\bottomrule
\end{tabular}
\caption{Only the smaller group pays for solving the systems. At
$k=\Omega(\log n)$ even a polynomial factor in $n$ per entry of
that group costs just $\exp(O(b))$ overall.}
\label{tab:cost}
\end{table}

Test $h$ occupied pairs by choosing one nonzero direction for each
and multiplying the numerators in this formula. The product has
degree at most $2h$ in at most $2b$ original variables. There are
at most $\binom{2b+2h}{2b}$ monomials in those variables.
In \cref{sec:fields} we distinguish patterns even across different
fields by comparing subset sums of the products. The resulting
factor per recorded pair is of order $(1+h/b)^2$, apart from the
cost of the few variables in $P,Q,R$.

\paragraph{What changes near density one?}
Testing whole supports needs $h$ of order $kb$, giving a factor
of order $k^2$. When $1-p$ is tiny this can overwhelm the probability
of finding the support. Instead, erase some edges of a successful
support and record its intersection with the missing edges.
The record tells us which edges to restore. This argument
(\cref{lem:selector}) keeps the full probability factor $p^{kb/2}$
but lets us take $h$ of order $(1-p)kb$. At the threshold,
$(1-p)k$ is only of order $\log(n(1-p))$ when $p\to1$.

\paragraph{What changes as the graph gets sparser?}
When $p\to0$ with $L=\log_{1/p}n\to\infty$, even the labels of
the basis cost a growing factor,
$n^{1/(k-1)}$ per pair. At $k=2L-2\log_{1/p}L+1$ this is
$(1+o(1))p^{-1/2}$. Multiplying by $p^{k/2}$ gives essentially
$p^{(k-1)/2}$, just as for a clique. Over a fixed finite field
we can record the coefficients directly. In \cref{thm:sparse}
the upper bound on the rate and the lower bound on the clique
number then agree up to a vanishing error before rounding.

\subsection{Why one extra receiver changes the count}\label{sec:extra-overview}

Suppose $r$ transmissions serve $m=rK+1$ receivers, where
$K=\omega(G)$, and take the least such $r$. Consider a fitting
matrix of rank $r$ on these receivers. A row with at most $K$
nonzeros would let us delete its support, saving one unit of rank
and leaving at least $(r-1)K+1$ receivers. So every row and column
must have at least $K+1$ nonzeros.

\paragraph{One representative per vertex.}
Each vertex outside the common basis names one representative it
meets in an occupied pair. This costs exactly the same as naming
one of $r$ labeled parts in a partition. If it meets only that
representative, both directed entries must be nonzero. We can set
both to one by scaling its row and column. No further information
about that vertex is needed to reconstruct the support from the
basis.

Let $z$ be the number of pairs we can still afford to record after
this first choice at each outside vertex. We pay for coefficients
only on the scale of $z$. Over a fixed finite field the cost is
at most a constant to the power $z$. Over all fields the main
extra cost is $L^{2z}$, where $L=\log_{1/p}n$. Each additional
pair leaves at most two entries unspecified. Vertices meeting only
one representative fall into cliques, so most pairs need no test
when $z$ is small. We need products of only $O(Lz)$ entry tests
in the polynomial count. This difference in cost accounts for
the two powers of $L$ separating the cutoffs in \cref{thm:exact}.

\paragraph{Where the exponent $3/2$ comes from.}
For a clique of size close to $K$, it is rare to find enough
common neighbors to bring the total to $K+1$. We will use cliques
within a small multiple of $\sqrt L$ of $K$. To force many such
cliques we need $z/r$ at most a small multiple of $\sqrt L$.
For a fixed finite field, the count in \eqref{eq:refined-log}
compares $z/r$ with $Km/n$, which is of order $rL^2/n$.
Equating this last quantity to $\sqrt L$ gives the scale
$r=n/L^{3/2}$. Over all fields the extra factor $L^2$ per pair
gives $r=n/L^{7/2}$.

\paragraph{Why the count leads to a contradiction.}
Since each of these cliques supplies a nearly complete set of
$K+1$ vertices, their scarcity forces the least offending rank to be small.
At small ranks the count gives $z<3r/2$. Yet nearly every
representative needs two units of this budget. A pair inside the
basis uses two units in the degree sum. An isolated representative
with a large class belongs to a clique that needs at least two further vertices,
each meeting more than one representative. Such cliques are
unlikely to share even one of those vertices.
\Cref{sec:isolated} turns this into the lower bound $z\ge(2-o(1))r$.

%% file: representatives.tex
\section{Finding representatives}\label{sec:representatives}

Fix a graph $G$ on $[n]$ and a field $\F$. Suppose $\best(G)\ge k$.
Choose a nonempty $V\subseteq[n]$ attaining $\best(G)$, and a matrix
$B$ of minimum rank fitting $G[V]$. We may divide each row by its
diagonal entry, preserving rank and all zero positions. From now on
the diagonal is one. Write $B[S,T]$ for a submatrix and use a colon
to select all rows or columns.

\subsection{Choosing a basis that treats every vertex equally}

Put $m=|V|$, $r=\rank B$ and $\rho=m/r=\best(G)$. For each nonempty
$S\subseteq V$, the matrix $B[S,S]$ fits $G[S]$. If its rank were
smaller than $|S|/\rho$, the sender would improve the rate by keeping
only the receivers in $S$. Consequently
\begin{equation}\label{eq:principal}
   \rho\ge k,\qquad
   \rank B[S,S]\ge |S|/\rho\quad(S\subseteq V).
\end{equation}
The empty set satisfies the inequality as well. Golovnev, Regev and
Weinstein~\cite[proof of Lemma~9]{GRW} test the rank on prefixes in
a sparsity ordering to extract a principal submatrix with sparse
bases. See also \cite[Lemma~2.2]{ABGMM}. Maximizing the rate gives
the rank inequality on \emph{every} subset. This lets us ask for the
row and column bases to use the same indices.

Call $I\subseteq V$ a \emph{common basis} if its rows form a basis
of the row space and its columns a basis of the column space.
For any row basis $J$ and column basis $K$, the matrix $B[J,K]$
is invertible. Indeed, a combination of the columns in $K$ that
vanishes on $J$ vanishes on every row, and the columns are independent.

The row and column matroids are each uniformly dense. In other words,
no subset has a larger ratio of size to rank than the whole set.
For a single matroid this means that a random basis can give all
indices equal inclusion probabilities~\cite[Theorem~1.1]{DM}.
We need one distribution that works on both sides.

\begin{lemma}[Uniform inclusion]\label{lem:bases}
Under \eqref{eq:principal}, there is a distribution on common bases
$I$ with $\Pr(i\in I)=1/\rho$ for each $i\in V$.
\end{lemma}

\begin{proof}
Let $f(S)=\rank B[S,:]$ and $g(S)=\rank B[:,S]$.
Both are at least $|S|/\rho$ by \eqref{eq:principal}.
Edmonds' matroid intersection theorem~\cite{Edmonds} in polyhedral
form says that a nonnegative vector $x$ with
$\sum_{i\in S}x_i\le\min\{f(S),g(S)\}$ for every $S$ is a convex
combination of indicators of sets independent on both sides.
Apply it to $x_i=1/\rho$. The expected size of a set in this
combination is $m/\rho=r$. Since no set can be larger, all sets
of positive weight are common bases.
\end{proof}

\Cref{sec:rounding} gives a direct rounding proof. We will only use
the individual inclusion probabilities. Indices within one basis
can be strongly dependent.

\subsection{How many positions do the representatives see?}

Write $S(B)$ for the set of unordered pairs $\{i,j\}$ with $i\ne j$
and at least one of $B_{ij},B_{ji}$ nonzero. We call these pairs
\emph{occupied}. Put $w=|S(B)|$ and let $d_i$ be the degree of $i$
in this set of pairs. Since $B$ fits $G[V]$, we have $S(B)\subseteq E(G)$.

\begin{lemma}[Representatives]\label{lem:representatives}
Suppose $2\le k\le\rho$ and set $b=\lfloor 2w/k\rfloor$.
There is a common basis $I$ for which
\begin{equation}\label{eq:degree}
          \sum_{i\in I}d_i\le b .
\end{equation}
Every vertex in $V\setminus I$ belongs to an occupied pair meeting $I$.
In particular,
\begin{equation}\label{eq:budget}
   r(k-1)\le m-r\le b,\qquad
   kb/2\le w<k(b+1)/2\le kb .
\end{equation}
\end{lemma}

\begin{proof}
The expected degree sum under \cref{lem:bases} is
$\sum_i d_i/\rho=2w/\rho\le2w/k$. Choose an outcome with sum no
larger than its expectation and use integrality. If column $j$ vanished
on the representative rows, it would vanish on their span, contradicting
$B_{jj}=1$. Thus each $j\notin I$ accounts for a distinct incident pair.
This proves $m-r\le b$, and $m/r\ge k$ gives the other inequality.
In particular $b\ge k-1\ge1$, so the bounds on $w$ follow from the floor.
\end{proof}

We record $I$ and the set $E_I$ of occupied pairs meeting $I$. This
recovers $V$ as $I$ together with all endpoints of the recorded pairs.
The degree sum in \eqref{eq:degree} counts a pair within $I$ twice.
We need this feature later, when we count entries in columns of $I$.

\begin{lemma}[Counting the positions]\label{lem:records}
For $2\le k\le n$ and a given $b$, the number of possible records
$(I,E_I)$ is at most
\[
                   (C n/k)^b n^{b/(k-1)}
\]
for an absolute constant $C$.
\end{lemma}
\begin{proof}
For fixed $r$, the representatives can be chosen in at most $n^r$ ways.
There are at most $nr$ positions for pairs incident to them. To describe
at most $b$ positions, pad the set with copies of one dummy position
until it is a multiset of size $b$. The number of possibilities is at most
\[
    \binom{nr+b}{b}
    \le \left[e\left(1+\frac{nr}{b}\right)\right]^b
    \le \left[e\left(1+\frac{n}{k-1}\right)\right]^b .
\]
Here we used \eqref{eq:budget}. The last expression is at most
$(C_1n/k)^b$. The sum over $r$ and the choices of $I$ contribute at most
$b n^{b/(k-1)}$ since $r\le b/(k-1)$. Absorb $b\le 2^b$ into the
first factor.
\end{proof}

For an equal partition into cliques of size $k$, we have $m=rk$ and
$w=m(k-1)/2$. In this case $b=m-r$, exactly the number of edges from
the representatives to the other vertices. This is why we measure the
description by $b$ even when the matrix has no visible partition.

We use $C$ for absolute positive constants that may increase from line
to line. At fixed density we will take $k$ of order $\log n$. Then
the choice of representatives costs only a constant factor per pair.
When $p\to0$, we will need to know this cost more precisely.

\section{The finite-field proof}\label{sec:finite}

For this section take $|\F|=Q$. Given the record $(I,E_I)$, specify
both directed entries of every recorded pair. There are at most
$Q^{2b}$ choices, including zero values. These choices and the unit
diagonal determine $B[:,I]$ and $B[I,:]$. As in
\cite[Lemma~6]{GRW}, these bases determine the entire matrix,
\begin{equation}\label{eq:skeleton}
       B=B[:,I]\,B[I,I]^{-1}B[I,:].
\end{equation}
To see this, write each column in the basis $B[:,I]$ and restrict
the resulting equations to the rows in $I$. The unique solution gives
the column's coordinates.

Over $\F_2$ even the values are automatic once we know which directions
are occupied. Over a larger fixed field the extra factor is still only
exponential in $b$. Before sampling $G$, take all descriptions
arising from unit-diagonal matrices satisfying \eqref{eq:principal}
with $b=\lfloor2w/k\rfloor$ and \eqref{eq:degree}, on all nonempty
subsets of $[n]$.

A fixed valid description forces all $w\ge kb/2$ occupied pairs
to be edges. By independence, its probability is at most $p^{kb/2}$.
If any group attains rate at least $k$, a best group yields one such
description. In particular the choice of the group has already been
counted. Hence \cref{lem:records} gives, for every $2\le k\le n$,
\begin{equation}\label{eq:finite-series}
  \Pr\left(\best(G)\ge k\right)
     \le \sum_{b\ge k-1}
           \left(\frac{C Q^2 n}{k}n^{1/(k-1)}p^{k/2}\right)^b .
\end{equation}
The sum runs over integers.

\begin{proof}[Proof of \cref{thm:finite}]
Take $k=2L-2\log_{1/p}L+A$ for a constant $A$. Then $k\sim 2L$,
$n^{1/(k-1)}\to p^{-1/2}$ and $np^{k/2}=L p^{A/2}$. For $A$
sufficiently large and then $n$ sufficiently large the ratio in \eqref{eq:finite-series} is below $1/2$. Since
$k\to\infty$, the sum tends to zero.

For comparison, the fixed-density coloring estimate of
McDiarmid~\cite{McD} for $\bar G=G(n,1-p)$ gives
\begin{equation}\label{eq:colorfixed}
       n/\cov(G)=2L-2\log_{1/p}L+O_p(1)
\end{equation}
with high probability. See \cite[Corollary~2]{Heckel} for a sharper
estimate. Thus $\best(G)$
and $n/\cov(G)$ differ by at most a constant. Both $\omega(G)$
and $n/\mr_{\F}(G)$ lie between them by \eqref{eq:two-routes}.
\end{proof}

\paragraph{Comparison with random bipartite supports.}
The unpublished companion manuscript \emph{Rank and matchings on
random supports} also optimizes a ratio before choosing sparse
bases. We use no result from that manuscript. There the
numerator is a matching size, the rank is binary, and the two
vertex sets can be chosen independently. Here each receiver prescribes
a diagonal position. The two directions of an off-diagonal pair depend
on the same random edge. This is why the common indices in
\cref{lem:representatives} matter.

%% file: fields.tex
\section{Counting supports over all fields}\label{sec:fields}

When the field can vary, a single record in \eqref{eq:skeleton}
can allow infinitely many coefficient choices. We need only the pattern of zero
entries. One could clear the determinant in that formula and count
polynomial zero patterns as in \cite{RBG,ABGMM}. The difficulty is
the degree. A product testing $h$ entries can have degree of order
$rh$ in the $O(b)$ variables describing the representative rows
and columns. Even at $h\asymp bk$, the resulting monomial count can
cost a factor polynomial in $r$ per recorded pair. At $r$ near
$n/\log n$, this loss can change the leading constant.

We will allow high degree in a much smaller group of variables.
The distinction matters because a polynomial factor in $n$ for each
of $O(b/k)$ variables costs $n^{O(b/k)}$ in total. At fixed density
this is only a constant factor per recorded pair. For smaller $p$
we keep track of it explicitly.

\subsection{Two changes of basis}

Keep the representatives $I$ from \cref{lem:representatives}. For a
matrix $D$ let $\nz(D)$ denote its number of nonzero entries.

\begin{lemma}[Three small intersections]\label{lem:aux}
There are a row basis $J$ and a column basis $K$ such that
\[
       P=B[J,I],\qquad Q=B[I,K],\qquad R=B[J,K]
\]
satisfy $\nz(P)+\nz(Q)+\nz(R)=O(b/k)$.
\end{lemma}
\begin{proof}
Choose $J$ and $K$ by two independent draws from \cref{lem:bases}.
Each column $i$ has at most $1+d_i$ nonzeros, and the same holds
for each row. Hence \eqref{eq:degree} gives
\[
  \expect\nz(P)=\frac{\nz(B[:,I])}{\rho}\le\frac{r+b}{\rho},
  \qquad
  \expect\nz(Q)=\frac{\nz(B[I,:])}{\rho}\le\frac{r+b}{\rho}.
\]
Each entry, including each diagonal entry, falls in $B[J,K]$ with
probability $1/\rho^2$ by independence of the two draws. Thus
\[
   \expect\nz(R)=\frac{\nz(B)}{\rho^2}\le\frac{m+2w}{\rho^2}.
\]
Now $r\le b$, $m\le2b$, $w\le kb$ and $\rho\ge k$. The expected
sum is $O(b/k)$, so some choice attains the claimed bound.
\end{proof}

Write row $i$ in the row basis $J$ with coordinate row $u_i$, and
column $j$ in the column basis $K$ with coordinate column $v_j$.
Restricting the first expansion to columns $I$ and the second to
rows $I$ gives two ordinary linear systems
\begin{equation}\label{eq:coordinates}
    u_i P=B[i,I], \qquad Qv_j=B[I,j].
\end{equation}
Their coefficient matrices are invertible by the basis property.
Evaluating the first expansion at column $j$ and then using the
second expansion on rows $J$ gives
\begin{equation}\label{eq:pairing}
                  B_{ij}=u_i B[J,j]=u_i Rv_j .
\end{equation}
The role of $I$ is to give the right-hand sides. The bases $J,K$
allow us to choose sparse systems.

For example, return to $B(t)$ in \cref{sec:overview}, in its original
scaling. Take $I=(1,2)$, $J=(1,4)$ and $K=(2,3)$. Row three is twice
row one minus row four. Column four is column three plus $t-1$ times
column two. Thus \eqref{eq:pairing} detects exactly the earlier cancellation,
\[
 B_{34}=
 \begin{pmatrix}2&-1\end{pmatrix}
 \begin{pmatrix}0&1\\-1&0\end{pmatrix}
 \begin{pmatrix}t-1\\1\end{pmatrix}
 =1+t.
\]

\paragraph{The data we fix before counting.}
In addition to $(I,E_I)$, record $J,K$ and the locations of the nonzeros
of $P,Q,R$. By \eqref{eq:budget} and \cref{lem:aux}, this takes
$O(b/k)$ indices or pairs of indices from $[n]$. There are at most
$n^{O(b/k)}$ choices, including the lengths of the lists. Thus
\cref{lem:records} still bounds the number of extended records by
$(Cn/k)^b n^{Cb/k}$, since $1/(k-1)\le 2/k$.

Yan et al.~\cite[Lemma~B.3 and Proposition~B.5]{Yan} also sample
row and column bases separately and count zero patterns in a
matrix completion problem with a fixed target. Here the common
indices in the first record let us pay once for each unordered pair.
The extra bases serve another purpose. They confine the high degrees
to the few variables describing $P,Q,R$.

\subsection{How many different cancellations are possible?}

For a family $\supp$ of occupied pair sets and a test set
$T\subseteq\binom{[n]}2$, define
\[
   \traces_h(\supp,T)
    =\{S\cap T:S\in\supp,\ |S\cap T|\le h\}.
\]
Such an intersection is called a trace. Taking $T$ to be all pairs
counts full supports. Later we will test only some pairs.

\begin{lemma}[Counting traces]\label{lem:traces}
Fix $k,b$ as in \cref{lem:records} and one extended record. Let $\supp$
be the supports of all matrices giving that record over all fields.
For every $T$ and every real $h\ge0$,
\[
      |\traces_h(\supp,T)|
         \le \left[C(1+h/b)^2\right]^b n^{Cb/k}.
\]
\end{lemma}

\begin{proof}
The record determines $V$, so we may intersect the test set $T$
with $\binom V2$ throughout the proof.
Use a variable for each directed off-diagonal position of the recorded
pairs, with the same variable wherever that entry occurs in the
right-hand sides of \eqref{eq:coordinates}. There are $s\le2b$ such
variables. In the right-hand sides fix the diagonal at one and
unrecorded positions at zero.
In the three auxiliary matrices use $t=O(b/k)$ fresh variables for the
listed entries. Even if blocks overlap, we give the copies separate
variables. Every genuine matrix supplies a consistent assignment, which
is all we need.

\paragraph{A polynomial that tests one entry.}
Substituting the two solutions from \eqref{eq:coordinates} into
\eqref{eq:pairing} gives
\[
 B_{ij}=\frac{F_{ij}}{\det(P)\det(Q)},\qquad
 F_{ij}= B[i,I]\operatorname{adj}(P)\,R\,\operatorname{adj}(Q)B[I,j].
\]
Here $\operatorname{adj}$ denotes the adjugate. The two outer vectors
are the only factors of this integer polynomial that use the $s$
original variables. Their combined degree is at most two. Each auxiliary variable occurs with exponent at most one
in a monomial, since the three blocks use separate variables and each
determinant term takes any position at most once. At an actual witness
both determinants are nonzero, so $F_{ij}$ tests exactly whether
entry $ij$ is nonzero.

\paragraph{A polynomial that identifies a trace.}
For each distinct trace $U$ of size at most $h$, choose a witnessing
matrix over some field. For each pair in $U$ choose an orientation
$ij$ that is nonzero in this witness. Let $F_U$ be the product of
the chosen polynomials $F_{ij}$, with empty product one. At its own
witness $F_U$ is nonzero. More generally,
\[
   F_U\text{ is nonzero at the witness for }U'
      \quad\Longrightarrow\quad U\subseteq U'.
\]
Indeed, both orientations of a pair in $U\setminus U'$ vanish there,
since every pair we test lies in $T$.

\paragraph{Why we can vary the field.}
We use Nelson's subset-sum argument~\cite[Theorem~2.1]{Nelson}.
All subset sums of the $F_U$ are distinct as integer polynomials.
If two sums were equal, cancel their common terms and take a
remaining trace $U$ of minimum size. No other remaining trace is
contained in $U$. Reduce the identity to the field of the witness
for $U$ and evaluate there. Exactly one term survives, a contradiction
in every characteristic.

\paragraph{Counting the sums.}
Put $\ell=\min\{\lfloor h\rfloor,|T|\}$. Every monomial has
total degree at most $2\ell$ in the first group of
variables and exponent at most $\ell$ in each auxiliary variable.
There are at most
\begin{equation}\label{eq:monomials}
       D=\binom{s+2\ell}{s}(\ell+1)^t
       \ \le\ \left[e(1+h/b)\right]^{2b} n^{O(b/k)}
\end{equation}
possible monomials. The inequality increases $s$ to $2b$ in the
binomial coefficient and uses $\ell\le n^2$ in the second factor.

To count integer polynomials we also need a bound on coefficient
size. The matrix product for $F_{ij}$ sums over four indices.
Each cofactor has at most $(r-1)!$ signed terms. Thus before collecting
like terms the expansion has at most $r^4((r-1)!)^2=r^2(r!)^2$ terms. A subset sum uses at most $2^{n^2}$ products
of at most $n^2$ such polynomials. Each coefficient therefore has
absolute value at most
\[
                  2^{n^2}\bigl(r^2(r!)^2\bigr)^{n^2}.
\]
Only polynomially many bits in $n$ are needed per coefficient. If there
are $N$ traces of size at most $h$, each of their $2^N$ distinct sums
can be written using $D\poly(n)$ bits. Hence $N\le D\poly(n)$.
Here $b/k\ge(k-1)/k\ge1/2$, so even for the smallest possible $b$
the factor $\poly(n)$ fits into $n^{O(b/k)}$ in \eqref{eq:monomials}.
This proves the claim.
\end{proof}

\subsection{The fixed-density threshold}

Let $\supp_b$ consist of the occupied pair sets $S(B)$ of all
unit-diagonal matrices satisfying \eqref{eq:principal} with
$\rho=m/r$ and $\lfloor 2|S(B)|/k\rfloor=b$, allowing every field
and every nonempty index set $V\subseteq[n]$. This finite family of
sets is fixed before the graph is drawn. In particular it includes
the possible supports for an optimal group chosen after seeing $G$.
Multiplying the trace count by the number of extended records gives,
uniformly in $T$,
\begin{equation}\label{eq:alltraces}
    |\traces_h(\supp_b,T)|\le
    \left[\frac{Cn}{k}n^{C/k}(1+h/b)^2\right]^b .
\end{equation}

\begin{proof}[Proof of \cref{thm:main}]
Take $T$ to be all pairs and $h=kb$. Every support in $\supp_b$ is
counted by \eqref{eq:budget}. If $\best(G)\ge k$ for any field, a best group witnesses
the containment of one of these supports for some $b$. Each support needs at least $kb/2$ edges, so the probability
is at most
\begin{equation}\label{eq:allseries}
    \sum_{b\ge k-1}
    \left[\frac{Cn}{k}n^{C/k}(1+k)^2p^{k/2}\right]^b .
\end{equation}
Put $k=2L+2\log_{1/p}L+A$. This time $np^{k/2}=p^{A/2}/L$.
Since $k/L\to2$ and $n^{C/k}\to p^{-C/2}$, a sufficiently large
constant $A=A(p)$ makes
the ratio smaller than $1/2$ for large $n$. Thus with high probability,
simultaneously for every $\F$,
\[
  \frac{n}{\cov(G)}\le\omega(G)\le\best(G)
           \le 2L+2\log_{1/p}L+O_p(1).
\]
The left endpoint is $2L-2\log_{1/p}L+O_p(1)$ by \eqref{eq:colorfixed}.
Both are asymptotic to $2L$, so the second line of
\eqref{eq:two-routes} gives the claim about minrank as well.
\end{proof}

%% file: dense.tex
\section{Varying the edge probability}\label{sec:dense}

Put $q=1-p$ and $d=nq$. When $d=\log n$, for example, the target
value of $k$ is about $2n\log\log n/\log n$. The extra factor
$(1+k)^2$ in \eqref{eq:allseries} is then much larger than the saving
from $p^{k/2}$. A graph contains a proposed support precisely when
the missing edges avoid it. Can we pay only for the typically small
intersection of a support with the missing edges?

The successful support itself has empty intersection with the missing
edges, precisely because we chose it that way. To see a typical
intersection, start from a successful outcome and erase some edges of
the selected support. If we remember the trace it leaves among the
missing edges, we can undo the erasure.

\subsection{A sampling bound from small intersections}

For a family $\supp\subseteq 2^\Omega$, recall that
$\traces_h(\supp,T)$ consists of its distinct intersections with $T$
having size at most $h$. The following bound uses the expected number
of these traces. It applies without any hypothesis on how the sets in
the family overlap.

\begin{lemma}[Selecting a support]\label{lem:selector}
Let every member of a family $\supp$ on a finite set $\Omega$ have
size at least the positive integer $w$. Form $R$ by including each
element independently with probability $q=1-p$, where $0<p<1$.
For $h\ge0$ and $X\sim\operatorname{Bin}(w,q)$,
\begin{equation}\label{eq:trace-selection}
 \Pr(\exists S\in\supp:\ S\cap R=\varnothing)
 \le \frac{p^w}{\Pr(X\le h)}
        \expect\bigl|\traces_h(\supp,R)\bigr|.
\end{equation}
In particular this probability is at most
$2p^w\max_{T\subseteq\Omega}|\traces_{2qw}(\supp,T)|$.
\end{lemma}

For a single set of size $w$, \eqref{eq:trace-selection} is an equality
for every $h$. The only trace is counted precisely when $X\le h$.
More generally, taking $h=w$ and bounding the number of traces by
$|\supp|$ recovers the ordinary union bound with cost $p^w$ per set.
The gain comes when many supports have the same small intersection.

\begin{proof}
Write $\mu(A)=\Pr(R=A)$. For each $A$ missing at least one member
of $\supp$, select the first $S$ disjoint from $A$ in a fixed order.
Choose a fixed $w$-element subset $W$ of this $S$. For every
$D\subseteq W$ with $|D|\le h$ form the pair
\[
                 (T,D)=(A\cup D,D).
\]
Since $A$ avoids $S$, we have $D=T\cap S$, so $D$ is a trace counted
at $T$. The pair determines the starting set $A=T\setminus D$.
In particular, distinct inputs cannot charge the same pair.

Give the pair weight $\mu(T)=\mu(A)(q/p)^{|D|}$. For a fixed
successful $A$, the total weight is
\[
  \mu(A)\sum_{j=0}^{\min(w,\lfloor h\rfloor)}
                  \binom wj(q/p)^j
     =\mu(A)p^{-w}\Pr(X\le h).
\]
For a fixed output set $T$, the total weight is at most
$\mu(T)|\traces_h(\supp,T)|$. Summing these two counts gives
\eqref{eq:trace-selection}. For $h=2qw$, Markov's inequality gives
$\Pr(X\le h)\ge1/2$.
\end{proof}

The weight comparison extends the single-element insertion in the
Bernoulli sampling argument of G\"artner and Welzl~\cite[Lemma~1.2]{GW}
to a set of elements. Recording a union and the part to remove is also
used in the minimum-fragment argument of Park and
Pham~\cite[proof of Lemma~2.1]{PP}. Here we insert every small subset
of a selected witness. This makes the number of possible records at
$T$ depend on distinct traces and preserves the factor $p^w$.

There is also a resampling interpretation. Resample the $w$ coordinates
of $W$ conditioned on at most $h$ hits. Each possible input leading
to $T$ contributes $\mu(T)p^w/\Pr(X\le h)$ in probability mass.
Bounding the ratio of incoming mass to $\mu(T)$ by its maximum, as in
\cite[Equations~(3)--(5)]{AIK}, gives the maximum-trace bound.
Summing at each $T$ gives the expectation in \eqref{eq:trace-selection}.

\subsection{One bound for the whole range of densities}

We will use a coloring estimate in the following form. The proof
in \cref{sec:coloring} is independent of the minrank bounds.

\begin{lemma}[Average clique size]\label{lem:color}
Under the hypotheses of \cref{thm:dense}, with high probability
\[
        a\,n/\cov(G)\ge 2x-2\log x-O(1+a).
\]
\end{lemma}

The first-order coloring asymptotic is known throughout this range.
For $\bar G$ of fixed density it is due to Bollob\'as~\cite{Bollobas}
and independently Matula and Ku\v{c}era~\cite{MK}. For sparse
$\bar G$ it is due to {\L}uczak~\cite{Luczak}. See also
\cite[Equation~(2)]{FMPS}. When $p\to0$ and $p=n^{-o(1)}$, apply
Isaev and Kang~\cite[Theorem~1]{IK} to the dense graph $\bar G$.
These results suffice for the first-order conclusions below.
We include the quantitative argument to compare the two rates
on the scale of the logarithmic correction.

\begin{proof}[Proof of \cref{thm:dense}]
Apply \cref{lem:selector} to $\supp_b$ on $\Omega=\binom{[n]}2$,
with $R$ the missing edges. Each support has size at least
$w=\lceil kb/2\rceil$ by \eqref{eq:budget}. A rate at least $k$ on
any set of receivers over any field forces some such support to miss
$R$. Since $w\le kb$, we may use \eqref{eq:alltraces} with
$h=2qkb$. Absorbing a constant factor into $C$, the probability
that some field has $\best(G)\ge k$ is at most
\begin{equation}\label{eq:denseseries}
  2\sum_{b\ge k-1}
    \left[\frac{Cn}{k}n^{C/k}(1+qk)^2p^{k/2}\right]^b .
\end{equation}
The probability cost per required edge is unchanged. The cost of
describing the support now depends on $qk$ in place of $k$.

To compare with the finite-field bound \eqref{eq:finite-series},
take a constant $A>0$ and put
\[
     k_\pm=\frac{2}{a}\bigl(x\pm\log x+A(1+a)\bigr).
\]
Both choices satisfy $k\sim 2x/a\to\infty$. Indeed, $a=o(x)$ since
either $p\le1/2$ and $x=\log n+O(1)$, or $a$ is bounded.
Also $k/n=O(x/d)=o(1)$ since $q\le a$.

Here is where the cost of choosing the bases enters. We have
\[
   \frac aq=a+\frac{a}{e^a-1}\le 1+a,
   \qquad
   a\log n=ax+a\log(1/q)\le ax+1.
\]
For the last inequality use $\log(1/q)=\log(1+1/(e^a-1))$.
Thus for either value of $k$,
\[
 \frac nk=O\left(\frac{(1+a)d}{x}\right),\qquad
 qk=O(x),\qquad n^{C/k}\le e^{C'(1+a)}.
\]
The constants can be chosen independently of fixed $A$ once $n$ is
large enough. The two choices of sign give
\[
   p^{k_+/2}=\frac{e^{-A(1+a)}}{dx},\qquad
   p^{k_-/2}=\frac{x e^{-A(1+a)}}{d}.
\]
Use $k_+$ in \eqref{eq:denseseries} and $k_-$ in
\eqref{eq:finite-series}. The factor $p^{k_+/2}$ is smaller than
$p^{k_-/2}$ by a factor of $x^2$. This absorbs the extra $(1+qk)^2$
in the all-fields estimate. Both ratios are bounded by
\[
             C''(1+a)e^{-(A-C')(1+a)},
\]
with $C''$ absolute for the all-fields bound and dependent on $Q$
for the finite-field bound.
Choose $A$ large enough to make the ratio at most $1/2$.
Since the initial exponents tend to infinity, both sums are $o(1)$.

We obtain the upper bound for all fields and the sharper one for
a fixed finite field. Applying the latter just to $\F_2$ bounds
$n/\cov(G)$ from above by \eqref{eq:two-routes}. Together with
\cref{lem:color} this gives the stated estimate for $n/\cov(G)$
and the matching lower bound for every $\best(G)$. Since
$\log x+1+a=o(x)$, both lines of \eqref{eq:two-routes} give the
first-order claims.
\end{proof}

\subsection{Where the additive one comes from}

For the comparison with one transmission we need just one large
clique. This is easier than covering all the receivers. We will use
the clique estimate in \cref{lem:oneclique}, proved with the same
overlap calculation as \cref{lem:color}.

\begin{proof}[Proof of \cref{thm:sparse}]
Write $L=(\log n)/a$ and $z=2L-2(\log L)/a+1$. We will prove
\begin{equation}\label{eq:window}
     \lfloor z-B/a\rfloor\le\omega(G)\le\best(G)\le z+A/a
\end{equation}
with high probability, for an absolute $B$ and a constant $A$ depending
only on the field. In \eqref{eq:finite-series} take $k=z+A/a$.
The cost of choosing the representatives cancels a factor $e^{-a/2}$,
since
\[
 \frac{\log n}{k-1}=\frac a2+\frac{\log L-A/2}{k-1}
                   =\frac a2+o(1),\qquad
 np^{k/2}=Le^{-a/2-A/2}.
\]
As $k\sim 2L$, the ratio tends to $C Q^2 e^{-A/2}/2$.
Choose $A=A(Q)$ to make this less than one. With high probability
$\best(G)\le z+A/a$. The lower bound in \eqref{eq:window} is
\cref{lem:oneclique}. The two estimates have the same center $z$.
The possible loss of one comes from rounding down to a clique size.
\end{proof}

%% file: exact.tex
\section{When one clique is exactly optimal}\label{sec:exact}

Write $K=\omega(G)$. The difference between $rK$ and $rK+1$
seems too small to detect by counting supports. Yet in a
counterexample of least rank that one extra receiver forces
\emph{every row and every column to have at least $K+1$ nonzeros}.

We count the occupied pairs at a common basis more carefully.
Each outside vertex needs one pair just to reach the basis.
Let $z$ be the budget for additional pairs, counting pairs inside
the basis twice. For small ranks the first moment forces $z<3r/2$.
But then almost every representative accounts for a nearly maximum
clique. We will see why these cliques require at least $(2-o(1))r$
units of the same budget. For larger ranks we will instead use
the scarcity of nearly maximum cliques with extra common neighbors.

\subsection{The cost of one more receiver}\label{sec:least}

Fix $0<p<1$ and set $L=\log_{1/p}n$. We may assume $K\ge2$,
since every group in an edgeless graph has minrank equal to its size.
Allow either all fields or a single fixed finite field.
Suppose some fitting matrix of rank $r$ serves more than $rK$
vertices. Choose the least such $r$ over all groups and all
\emph{allowed} fields. Keep any $m=rK+1$ vertices and normalize
the diagonal of the resulting matrix $B$ to one. Its rank is still
$r$, since a smaller rank would contradict minimality. Write $V$
for its index set.

\begin{lemma}\label{lem:least}
The matrix $B$ satisfies \eqref{eq:principal} with $\rho=m/r$ and
$k=K$. Every row and column of $B$ has at least $K+1$ nonzeros.
\end{lemma}
\begin{proof}
A principal submatrix of rank $s<r$ has order at most $sK$ by
minimality. At rank $r$ the required bound is immediate.
Deleting the support of a row from the columns lowers the rank,
since restriction kills a nonzero vector in the row space. Deleting
the same indices from the rows leaves a principal submatrix of
order at most $(r-1)K$. We must therefore have deleted at least
$m-(r-1)K=K+1$ indices. Apply the same argument to the transpose.
\end{proof}

Let $w=|S(B)|$. Every occupied degree is at least $K$, so
$m\le b=\lfloor 2w/K\rfloor\le m(m-1)/K=mr$. Put
\begin{equation}\label{eq:excess}
   \Delta=b-m,\qquad z=b-(m-r)=r+\Delta .
\end{equation}
Choose a common basis $I$ by \cref{lem:representatives} with $k=K$.
Write $a_I$ for the number of occupied pairs within $I$, and $t_v$
for the number of representatives met by $v\notin I$ in occupied
pairs. Let $X=\{v\notin I:t_v\ge2\}$. After counting one pair for
each outside vertex, the degree sum on $I$ gives
\begin{equation}\label{eq:extra-pairs}
      2a_I+|X|\le 2a_I+\sum_{v\notin I}(t_v-1)\le z .
\end{equation}

For each $i\in I$, let $C_i$ consist of the outside vertices that
meet only $i$. Both $B[v,I]$ and $B[I,v]$ for $v\in C_i$ are
supported exactly at $i$, since neither can vanish. By
\eqref{eq:skeleton} all rows in $C_i$ are proportional, and so are
all columns. The nonzero diagonal makes $C_i$ a clique. Its vertices
have the same closed neighborhood in the graph of occupied pairs,
of size at least $K+1$ by \cref{lem:least}. Write $\delta_i$ for
the deficit of $C_i$ from $K$. Counting $V\setminus I$ gives
\begin{equation}\label{eq:deficits}
  \delta_i=K-|C_i|\ge0,\qquad
  \sum_{i\in I}\delta_i=r-1+|X|\le r-1+z .
\end{equation}
If an occupied pair joins two classes, proportionality makes every
pair between them occupied. Thus two classes of size greater than
$K/2$ have no occupied pair between them.

\subsection{The clique threshold and nearly complete sets}\label{sec:core}

We need two facts about the host graph. The first keeps the leading
constant in the count of the $m-r$ compulsory pairs. The second
distinguishes the extra pairs needed by different representatives.

Write $\mu_s=\binom ns p^{\binom s2}$ and let $t$ be the largest
integer with $\mu_t>L$. We claim that with high probability
$K\in\{t,t+1\}$. This version of the classical clique estimate
\cite{Matula,BE} will let us use $\mu_{K+1}\le L$.

Indeed, $t=2L-2\log_{1/p}L+O_p(1)$. To see this, for
$s=2L-2\log_{1/p}L+u$ with bounded $u$, Stirling's formula gives
\[
   \frac{\log\mu_s}{s}
     =1-\log 2+\frac{1-u}{2}\log(1/p)+o(1).
\]
For sufficiently negative fixed $u$ this gives $\mu_s>L$, and
for sufficiently positive fixed $u$ it gives $\mu_s<1$, allowing
for integer rounding. The ratios
$\mu_{s+1}/\mu_s=(n-s)p^s/(s+1)$ decrease in $s$.
In particular $\mu_{t+2}\le L(n-t-1)p^{t+1}/(t+2)=O_p(L^2/n)$.
Thus with high probability $K\le t+1$.

For the number of $t$-cliques the contribution of overlap
$j\ge2$ to the variance divided by $\mu_t^2$ is at most
\[
  \frac{\binom tj\binom{n-t}{t-j}}{\binom nt}\,p^{-\binom j2}
  \ \le\
  \begin{cases}
   [(et^2/n)p^{-t/4}]^j & j\le t/2,\\
   \mu_t^{-1}[tnp^{(t+j-1)/2}]^{t-j} & j>t/2.
  \end{cases}
\]
Both bases in brackets are at most $n^{-1/2+o(1)}$. At $j=t$
the term is $1/\mu_t=o(1)$. Overlaps of zero or one
give independent events. Thus the normalized variance is $o(1)$,
and a $t$-clique exists with high probability, proving the claim.

In every probability bound below we fix a deterministic
$K\in\{t,t+1\}$ and sum over these two choices at the end.
We never condition on the clique number. Stirling's formula gives
\begin{align}
 (K+1)\log\left(\frac{en}{K}p^{K/2}\right)
   &=\log\mu_{K+1}+\tfrac12\log(2\pi(K+1)) \notag\\
   &\quad +(K+1)\log(1+1/K)+O(1/K+K^2/n)
     \le O_p(\log K). \label{eq:clique-constant}
\end{align}
In particular $p^{K/2}=O_p(K/n)$. We will need the sharper
one-sided estimate in \eqref{eq:clique-constant} as well.

Put $D=\sqrt L/2$. A \emph{configuration} is a set of $K+1$
vertices with a designated \emph{core} of size at least $K-D$,
such that every pair in the set meeting the core is an edge of $G$.
Only pairs outside the core are exempt.

\begin{lemma}\label{lem:cores}
With high probability there are at most $n^{1/3}$ configurations
and no two have a nonempty intersection that avoids both cores.
\end{lemma}
\begin{proof}
The expected number of configurations is at most
\begin{equation}\label{eq:almost}
 \mu_{K+1}\sum_{j=0}^{\lfloor D\rfloor+1}
          \binom{K+1}j p^{-\binom j2}
    \le n^{1/8+o(1)} .
\end{equation}
Indeed, choose the $j$ vertices outside the core. The binomial
coefficients and $\mu_{K+1}\le L$ cost at most $\exp(O_p(D\log K))$,
and $p^{-D(D+1)/2}=n^{1/8+o(1)}$. Markov's inequality gives the
first claim.

For a pair of placements intersecting only outside both cores, no
edge is required by both. The probability that both occur is
therefore the product of the two individual probabilities. For
fixed core sizes, at most a fraction $(K+1)^2/n$ of all ordered
pairs of placements intersect at all. Thus the expected number of
pairs of the indicated kind is at most $(K+1)^2/n$ times the square
of the bound in \eqref{eq:almost}, which tends to zero.
\end{proof}

\subsection{Counting only the extra choices}\label{sec:refined}

Fix $K,r,z$ and $m=rK+1\le n$. Before drawing $G$, consider all
unit-diagonal matrices of rank $r$ over the allowed fields, on any
$m$ of the $n$ labels, with $b=m-r+z$. Impose the conclusions of
\cref{lem:least} and require the graph of occupied pairs to have
clique number at most $K$. These deterministic conditions suffice
for all the observations in \cref{sec:least}. Every least
counterexample for the actual clique number occurs in this family.

Choose the $m$ labels and a common basis $I$ satisfying
\eqref{eq:degree}. For each outside vertex designate one representative
it meets, at a cost of at most $r^{m-r}$ choices. Record the remaining
occupied pairs meeting $I$, including those within $I$. There are at most
$z$ such pairs among at most $mr$ positions. Padding with a dummy
position, as in \cref{lem:records}, costs at most
$\binom{mr+z}{z}\le(2emr/z)^z$ since $z\le mr$.

The record determines $I$, $X$ and every $C_i$. Write $T$ for the
maximum number of full supports possible for one such record.
For a fixed finite field let $\gamma=1$. When we allow every field
let $\gamma=L^2$.

\begin{lemma}[Supports for a fixed record]\label{lem:extra}
For one fixed field of size $Q$ we have $T\le(4Q^2)^z$.
Over all fields together,
\[
             T\le L^{2z}\exp\bigl(O_p(z+r\log K)\bigr).
\]
\end{lemma}
\begin{proof}
We first reduce the number of free entries at the representatives.
For a finite field this will already suffice.

\paragraph{Choosing the scale at each outside vertex.}
For $v\notin I$ choose a nonzero in $B[v,I]$ and one in $B[I,v]$.
Record their locations. There are at most $t_v^2$ choices, even
when the two locations differ. The total cost is at most
$\prod_{v\notin I}4^{t_v-1}\le4^z$. Scale row $v$ and column $v$
independently to set both entries to one. Call the result $B'$.
These operations preserve the support and all bases. The diagonal
outside $I$ may change, but $B'[I,I]=B[I,I]$.

Of the $2t_v$ possible entries for $v$, only $2(t_v-1)$ remain
unspecified. Pairs inside $I$ cost two entries each. Thus the two
outer matrices $B'[:,I]$ and $B'[I,:]$ together have at most
\[
        2a_I+2\sum_{v\notin I}(t_v-1)\le 2z
\]
unknown entries, counting identical positions just once. Over a
fixed field \eqref{eq:skeleton} now gives the first bound.

\paragraph{Where can the support vary?}
For the all-fields bound, let $U_0$ be the union of the classes
$C_i$ of size greater than $K/2$ and put $W=V\setminus U_0$.
The support on $U_0$ is already determined. It consists of the
pairs within the individual classes. Each remaining class has size
at most its deficit, so \eqref{eq:deficits} gives
\[
      |W|\le r+|X|+\sum_i \delta_i\le4z .
\]
Two sparsity estimates will let us test just the pairs meeting $W$.
First, every vertex in $U_0$ has a single nonzero on $I$ in each
direction. By the degree sum on $I$,
\[
 \max\{\nz(B'[W,I]),\nz(B'[I,W])\}\le r+b-|U_0|=|W|+z\le 5z.
\]
Second, $\nz(B')\le m+2w<m+K(b+1)$. Removing the rows in $U_0$
subtracts at least $(K+1)|U_0|$ nonzeros by \cref{lem:least}.
The column calculation is identical. Hence
\begin{equation}\label{eq:exception-weight}
 \max\{\nz(B'[W,:]),\nz(B'[:,W])\}
     \le (K+1)|W|+K(\Delta+1)\le 7Kz.
\end{equation}

\paragraph{How many entries are needed to solve the systems?}
Draw independent common bases $J,J'$ by \cref{lem:bases}. As in
\cref{lem:aux}, put
\[
          P=B'[J,I],\qquad Q_0=B'[I,J'],\qquad R=B'[J,J'] .
\]
In $P$ count nonzeros on rows from $W$, in $Q_0$ those on columns
from $W$, and in $R$ those with either endpoint in $W$. By the two
estimates above, the expected total is at most
\[
     \frac{10z}{\rho}+\frac{14Kz}{\rho^2}\le \frac{24z}{K}.
\]
For the last term we used independence
of the two draws, including for a diagonal position. Fix a choice
attaining this bound.

Naming the bases in increasing order costs at most
$\binom mr^2=\exp(O(r\log K))$.
Listing these exceptional positions costs $m^{O(z/K)}=\exp(O_p(z))$.
Each other row of $P$ and column of $Q_0$ is a known coordinate vector
by the scaling. On $U_0\times U_0$, the only possible nonzeros of $R$
are same-class positions. There are at most $r$ of them since a basis
takes at most one vertex from each such class.

\paragraph{Counting the cancellations.}
As in \cref{lem:traces}, use the numerator
\[
        B'[i,I]\operatorname{adj}(P)\,R\,\operatorname{adj}(Q_0)B'[I,j]
\]
to test entry $ij$. Use fresh variables in the auxiliary blocks even
when positions coincide. Put the at most $2z$ unknowns of the outer
matrices and the at most $r$ same-class entries of $R$ on $U_0$
in the first group. This includes any such diagonal entries of $R$
whose values changed. The combined degree in this group is at most
three. Each of the $O(z/K)$ remaining variables has exponent at most
one in any monomial.

Distinct full supports have distinct traces on the pairs meeting $W$.
Each occupied pair meeting $W$ contributes a nonzero to at least
one of the two matrices in \eqref{eq:exception-weight}. Thus each
trace has size at most $h=14Kz$. The trace products use at most
\[
     \binom{2z+r+3h}{2z+r}(h+1)^{O(z/K)}
       \le (C'K)^{2z+r}\exp(O_p(z))
\]
possible monomials. Here $h/(2z+r)=O(K)$ and $\log(h+1)=O_p(K)$.
The integer subset-sum argument in \cref{lem:traces} bounds the
number of traces by this quantity times $\poly(m)$. Its coefficient
estimate still applies, since setting some variables to one cannot
increase the number of terms before collection. Also $m=rK+1\le Kz+1$.
Including the costs of the locations and bases, we obtain
\[
    \log T\le (2z+r)\log K+O_p(z+r\log K)
            \le 2z\log L+O_p(z+r\log K),
\]
since $K=\Theta_p(L)$. This proves the claim.
\end{proof}

\subsection{How far the count reaches}\label{sec:reach}

Let $P_{r,z}$ be the probability that $G$ contains a support in the
family just counted. There are at least $Kb/2$ required edges.
Each support is fixed independently of $G$, so
\begin{equation}\label{eq:refined-count}
 P_{r,z}\le
 \binom nm\binom mr r^{m-r}
 \left(\frac{2emr}{z}\right)^z T\,p^{K(m+\Delta)/2}.
\end{equation}
It is important that the factor $r^{m-r}$ has no constant multiplying
$r$ inside the power. Such a constant could cost $\exp(\Theta(m))$
when the desired saving is only exponential in $z$.

Applying $\binom uv\le(eu/v)^v$ and using $z=r+\Delta$ gives
\begin{align*}
 \log P_{r,z}
 &\le m\log\left(\frac{enr}{m}p^{K/2}\right)
   +\Delta\log(mp^{K/2})-z\log(z/r)\\
 &\qquad +2r\log(m/r)+r+z\log(2e)+\log T .
\end{align*}
Since $rK/m\le1$, the first term is at most $O_p(r\log K)$ by
\eqref{eq:clique-constant}. For the second term we may use the
coarser $p^{K/2}=O_p(K/n)$. By \cref{lem:extra},
$\log T\le z\log\gamma+O(z+r\log K)$. Here and below the constants
may depend on $p$ and, in the fixed-field case, on the field.
Absorbing $r\log\gamma=O(r\log K)$ gives
\begin{equation}\label{eq:refined-log}
 \log P_{r,z}\le
    \Delta\log\left(\frac{\gamma K m}{n}\right)
       -z\log(z/r)+O(z+r\log K).
\end{equation}

\begin{lemma}\label{lem:two-budgets}
There is a constant $c>0$ such that with high probability every
least counterexample over the allowed fields satisfies both implications
\[
 \begin{aligned}
 r\le \frac{c n}{\gamma L^{3/2}} &\quad\Longrightarrow\quad \Delta<rD/4,\\
 r\le \sqrt n &\quad\Longrightarrow\quad \Delta<r/2 .
 \end{aligned}
\]
\end{lemma}
\begin{proof}
For the first line suppose $\Delta\ge rD/4$. Then
$z/r\ge\sqrt L/8$ and $\gamma Km/n\le C_p c\sqrt L$, since
$m=rK+1$ and $K=O_p(L)$. The explicit terms in \eqref{eq:refined-log}
satisfy
\[
   \Delta\log\left(\frac{\gamma Km/n}{z/r}\right)-r\log(z/r)
          \le\Delta\log(8C_pc).
\]
We have $\Delta\ge z/2$ and $r\log K=o(z)$ uniformly for large $n$.
Choose $c$ small enough to give $\log P_{r,z}\le-2z$.
There are at most $z$ choices of $r$ for each $z$, so the sum is
at most $\sum_{z\ge D/4} z e^{-2z}=o(1)$.

For the second line suppose $\Delta\ge r/2$. Then $z\le3\Delta$,
and $\gamma Km/n\le n^{-1/3}$ for large $n$ in either case.
Thus \eqref{eq:refined-log} gives
$\log P_{r,z}\le-(\Delta/4)\log n$ since $\log K=o(\log n)$.
Sum over the positive integers $\Delta$ and the at most $2\Delta$
possible $r$ for each $\Delta$. This costs at most
$\sum_{\Delta\ge1}2\Delta n^{-\Delta/4}=o(1)$.
Both bounds hold after summing over the bounded list of $K$.
\end{proof}

\subsection{Why the extra pairs cannot be shared}\label{sec:isolated}

\begin{proof}[Proof of \cref{thm:exact}]
Work on the high probability events above, with $K=\omega(G)$.
Suppose a counterexample exists in the claimed range and choose one
of least rank over the allowed fields. Let
\[
              H=\{i\in I:\delta_i\le D\},\qquad h=|H|.
\]
By the first line of \cref{lem:two-budgets} and \eqref{eq:deficits},
$\sum_i \delta_i\le 2r+rD/4\le rD/2$ for large $n$. Thus $h\ge r/2$.
Each $C_i$ with $i\in H$ is the core of a configuration. Indeed,
extend it to $K+1$ vertices in its common closed neighborhood.
The cores are distinct. By \cref{lem:cores},
$r\le 2n^{1/3}\le\sqrt n$.

We may now use the second line of \cref{lem:two-budgets}. We get
\begin{equation}\label{eq:tight-budget}
    z<3r/2,\qquad \sum_i \delta_i<5r/2,\qquad
    h\ge (1-5/(2D))r>3r/4
\end{equation}
for large $n$. We show that $z\ge 2h$ by accounting separately for
representatives that meet another representative and those that do not.

\paragraph{Representatives with a neighbor in the basis.}
Consider the graph on $I$ of occupied pairs, with $a_I$ edges.
Let $A=B[I,I]$. For distinct $i,j\in H$, choose $u\in C_i$ and
$v\in C_j$. Both classes have size greater than $K/2$, so there
is no occupied pair between them. By \eqref{eq:skeleton},
\[
             0=B_{uv}=B_{ui}(A^{-1})_{ij}B_{jv}.
\]
Both outer entries are nonzero. Thus $(A^{-1})[H,H]$ is diagonal.

Each connected component on $I$ gives a separate invertible block
of $A$ and hence of $A^{-1}$. A component of order at least two
cannot lie entirely in $H$, since its inverse block would be diagonal,
making the original block diagonal with no occupied edge. A component
of order $t\ge2$ therefore contains at most $t-1$ members of $H$
and has at least $t-1$ edges. In total at most $a_I$ members of $H$
have a neighbor in $I$.

\paragraph{Isolated representatives.}
For each remaining $i\in H$, row and column $i$ of $A$ are the
corresponding unit vectors. By \eqref{eq:skeleton}, each $v\in C_i$
has row proportional to row $i$ and column proportional to column
$i$. Hence $C_i\cup\{i\}$ is itself a clique with a common closed
occupied neighborhood of size at least $K+1$. Every other vertex
in this neighborhood belongs to $X$. Indeed, it meets $i$, lies
outside $I$ by isolation, and would belong to $C_i$ if it met only $i$.

Extend this enlarged core to a configuration of size $K+1$ in the
neighborhood. It needs at least two vertices of $X$, since with at
most one outside vertex every pair would meet the core and we
would have a $(K+1)$-clique. The enlarged cores for distinct isolated
representatives are disjoint and avoid $X$. Any intersection of the
chosen configurations would therefore avoid both cores, contrary to
\cref{lem:cores}. So $|X|\ge 2(h-a_I)$. Finally \eqref{eq:extra-pairs}
gives
\[
                z\ge 2a_I+|X|\ge 2h>3r/2 ,
\]
contradicting \eqref{eq:tight-budget}. Taking $\gamma=L^2$ for all
fields and $\gamma=1$ for one fixed finite field proves the theorem.
\end{proof}

\paragraph{Why excluding independent sets is insufficient.}
Bohman, Michelen and Mubayi~\cite{BMM} study sets inducing no
$K_{r+1}$ in $\bar G$ at density $1/2$. Their argument also uses
sets that are close to cliques in $G$. To compare the two conclusions,
fix $r\ge2$. For each large $k$, take the first $n$ for which
$\binom n{k+1}2^{-\binom{k+1}2}\ge 1/k$. By Stirling's formula
$k=2\log_2 n+O(\log\log n)$, so one increment in $n$ multiplies
this expectation by $1+o(1)$. Thus $\omega(G)\le k$ with high
probability. On the other hand, the expected number of $(k+1)$-sets
with exactly $r-1$ edges in $\bar G$ is
\[
     (1+o(1))\,\frac1k\binom{\binom{k+1}2}{r-1}.
\]
This tends to infinity and is below $n^{1/4}$. By
\cite[Theorem~1 with $j=1$]{BMM}, with high probability some
$rk+1$ vertices induce no $K_{r+1}$ in $\bar G$. The two parts
of that theorem compare the existence probability to the probability
that a Poisson variable with the displayed mean is positive.
Since $rk+1\ge r\omega(G)+1$, the independent-set obstruction
would allow a gain that the rank bound rules out.

%% file: consequences.tex
\section{Consequences for coding and coloring}\label{sec:consequences}

\subsection{Serving overlapping groups}\label{sec:covering}

Suppose a receiver can get half its message in one group and half
in another. Can a clever choice of groups beat a clique partition?
Hu, Tamo and Shayevitz~\cite[program~(6) and discussion after Theorem~5]{HTS}
allow a fractional cover by induced subgraphs. They even allow a
different finite field for each group.

Let $\mathcal F$ consist of one finite field or of all finite fields.
For each nonempty $U\subseteq V(G)$, let
$c(U)=\min_{\F\in\mathcal F}\mr_{\F}(G[U])$. Write
\[
 c^*(G)=\min\left\{\sum_U x_U c(U) :
        x_U\ge0,\ \sum_{U\ni i} x_U\ge1\ \text{for each } i\right\}.
\]
Here $x_U$ measures the fraction of a message assigned to group $U$.
Clear denominators in a rational optimum. If $x_U=a_U/t$, use
group $U$ a total of $a_U$ times. Each receiver occurs at least
$t$ times, enough to assign each of its $t$ message blocks to one
occurrence. Fill any unused occurrences with zeros. Over one field
we can now concatenate the scalar codes~\cite[Theorem~5]{HTS}.

With different fields, measure the rate asymptotically in bits.
In each occurrence, pack a block of $B$ bits per receiver into
$\lceil B/\log_2|\F|\rceil$ symbols of the group's field. Encode the
transmitted symbols jointly in bits. For a fixed graph, cover and
choice of fields, rounding costs a bounded number of bits per
occurrence. The overhead per input bit tends to zero as $B$ grows.

\begin{corollary}\label{cor:covering}
Under the hypotheses of \cref{thm:dense}, with high probability
$c^*(G)=(1+o(1))\cov(G)$ for either choice of $\mathcal F$.
For one fixed finite field $\F$, with $a$ and $x$ as in that theorem,
with high probability
\[
           \frac{an}{c^*(G)}=2x-2\log x+O_\F(1+a).
\]
\end{corollary}

\begin{proof}
Set $M=\max_{\F\in\mathcal F}\best(G)$. This maximum exists since
each rate is a ratio of two positive integers at most $n$.
Charge each receiver $1/M$. This is the largest uniform price
whose sum on any $U$ is at most $c(U)$, since some group and field
attain $M$. Hence every feasible cover costs at least
\[
       \frac1M\sum_U x_U |U|
        =\frac1M\sum_{i=1}^n\sum_{U\ni i}x_U\ge\frac nM.
\]
A clique partition is feasible and costs $\cov(G)$. Thus
$n/\cov(G)\le n/c^*(G)\le M$. Both claims follow from
\cref{thm:dense}.
\end{proof}

For a single field, a cover code is one way to construct a vector
linear code. General vector linear codes allow arbitrary matrix blocks,
as in the fractional minrank formulation discussed in
\cite[Remark~2]{HTS} and \cite{Blasiak,SAD,BC}. Thus the cover cost is
an upper bound on their optimum. Our lower bound leaves
open both the general vector linear rate and the nonlinear rate.

\subsection{Two conventions for orthogonality}

In Alon's question~\cite{AlonOW}, an orthogonal representation of $G$
assigns real unit vectors to the vertices so that \emph{nonadjacent}
vertices get orthogonal vectors. Write $d_{\R}(G)$ for the least possible
dimension. In quantum coloring it is convenient to ask for orthogonality
on \emph{edges}. Write $\xi(H)$ for the least dimension of such a
representation of $H$ by complex unit vectors.

A rank-one quantum coloring of $H$ with $s$ colors assigns to each
vertex $v$ an orthonormal basis $(u_{v,1},\ldots,u_{v,s})$ of $\C^s$
such that $u_{v,i}$ and $u_{w,i}$ are orthogonal for every edge $vw$
and every $i$. Let $\chi_q^{(1)}(H)$ be the least such $s$.
Here the subscript $q$ denotes quantum coloring.

\begin{proof}[Proof of \cref{cor:quantum}]
The Gram matrix of a real representation of $G$ fits $G$ and has rank
at most its dimension. Conversely, assigning a standard basis vector
to each clique of a partition gives a representation. Hence
\[
       \mr_{\R}(G)\le d_{\R}(G)\le\chi(\bar G).
\]
For a complex representation of $H$, its Hermitian Gram matrix
fits $\bar H$. This gives the first inequality below. The last two
are due to Cameron et al.~\cite[Proposition~7]{CMNSW}. For one,
take the first vector of each basis. For the other, use a different
cyclic shift of the standard basis for each classical color. Thus
\[
       \mr_{\C}(\bar H)\le \xi(H)\le
       \chi_q^{(1)}(H)\le\chi(H).
\]
Set $H=\bar G$. Both displays now have the same upper bound
$\chi(\bar G)$, and \cref{thm:dense} makes each lower bound
asymptotic to it.
\end{proof}

For fixed $s\in(0,1)$, taking $p=1-s$ gives the proposed asymptotic
bound for $H=G(n,s)$ in \cite[Section~7]{CMNSW}. The conjecture there
asks for exact equality with the unrestricted quantum chromatic number.
Taking a single vector for one color uses the rank-one hypothesis.
The distinction matters even on small graphs. Lalonde~\cite{Lalonde}
gave a graph on 21 vertices whose rank-one quantum chromatic number
is five and whose unrestricted quantum chromatic number is four.

\section{What could still beat a clique?}\label{sec:questions}

\paragraph{Can a long binary linear code gain even one receiver?}
Take $G=G(n,1/2)$. Is $\Lambda_{\F_2}(G)=\omega(G)$ with high
probability? Equivalently, can we rule out a group of $r\omega(G)+1$
receivers served by $r$ binary linear transmissions, for every $r$ at once?
\Cref{thm:exact} rules this out up to $c n/L^{3/2}$ transmissions,
where $L=\log_2 n$ and $c>0$ is a constant. A counterexample would
require $r<n/\omega(G)\sim n/(2L)$. Thus the remaining range spans
a factor of order $\sqrt L$.

Where does the proof stop? In the binary case the main terms in
\eqref{eq:refined-log} compare $Km/n$, of order $rL^2/n$, with
$z/r$. To conclude that many classes have deficit $O(\sqrt L)$,
we need to exclude $z/r$ just above a small constant times
$\sqrt L$. At $r=n/L^{5/4}$ the first quantity already has order
$L^{3/4}$. The count alone no longer gives the required saving.
Allowing much larger deficits would also weaken the estimate for
nearly complete sets in \eqref{eq:almost}.

\paragraph{How much can the field matter?}
Can the exponent $7/2$ in \cref{thm:exact}(i) be reduced to $3/2$?
The loss comes from counting the possible cancellations on pairs
that meet $W$ in \cref{lem:extra}. Even for unrestricted lengths
there is a related question. At fixed $p$, is $\max_{\F}\best(G)-\omega(G)$ bounded with high
probability? Even the real case would be interesting. The proof of
\cref{thm:main} loses $O_p(\log\log n)$ here. The matrix $B(t)$
in \cref{sec:overview} shows why we have to account for cancellations.
Can a single record allow enough different supports close to the
minimum possible size to make this loss necessary?

\paragraph{What if each message has many symbols?}
For $G=G(n,1/2)$ let $h_t(G)$ be the minimum of $\rank_{\F_2}(B)/t$
over block matrices with $B_{ii}=I_t$, with zero blocks on nonedges
and with arbitrary $t$ by $t$ blocks on edges. The infimum over $t$
is the binary fractional Haemers bound~\cite{BC}, or equivalently
the optimal binary vector linear broadcast rate~\cite{Blasiak,SAD,HTS}.
Is $\inf_{t\ge1}h_t(G)\sim\cov(G)$ with high probability?
The cover argument in \cref{sec:covering} addresses only codes
assembled from scalar codes on groups. Even $t=2$ poses a difficulty
for a direct count. All four positions of an off-diagonal block
depend on the same random edge. A proof for each fixed $t$ would
still have to control a block length chosen after seeing $G$.

\paragraph{Must efficient matrices resemble clique partitions?}
In \cref{sec:exact} the vertices seen by just one representative
fell into cliques. Could a similar statement explain the structure
of all nearly optimal codes? A small set of receivers can change
the answer.

Fix $p\in(0,1)$. Start with the block matrix of a minimum clique
partition of $G(n,p)$. Replace the first $s=\lceil(\log n)^2\rceil$
rows by the indicators of the corresponding closed neighborhoods.
The resulting matrix fits $G$ over every field. Its rank increases by
at most $s=o(n/\log n)$, so it remains asymptotically optimal. Yet its
support contains every edge between the first $s$ vertices and the
remaining vertices. With high probability there are $\Omega(n\log^2 n)$
such edges, by concentration of a binomial variable. Every clique
partition uses only $O(n\log n)$ pairs with high probability. Indeed,
the expected number of cliques of size $t=\lceil3\log_{1/p}n\rceil$
is at most $n^t p^{\binom t2}=o(1)$, and a partition with parts of size
at most $t$ uses at most $nt/2$ pairs.

The proof controls how many pairs meet the representatives. To recover
a partition one would need to know how those pairs are distributed.
The example suggests allowing exceptional vertices, even over $\F_2$.

\begin{mainopenproblem}
Fix $0<p<1$. For every $\varepsilon>0$, does there exist $\eta>0$
such that with high probability the following holds for $G=G(n,p)$?
For every binary matrix $M$ fitting $G$ with
$\rank_{\F_2}M\le (1+\eta)\cov(G)$, one can delete at most
$\varepsilon n$ vertices so that the remaining occupied pairs differ
in at most $\varepsilon n\log n$ places from the within-part pairs of
some clique partition of the remaining graph.
\end{mainopenproblem}

%% file: rounding.tex
\section{Rounding the uniform weights}\label{sec:rounding}

Here is an elementary proof of the special case of matroid intersection
used in \cref{lem:bases}. Think of a coordinate $x_i$ as the probability
that index $i$ will be chosen. Initially $x_i=r/m$ for every $i$. Write
$x(S)=\sum_{i\in S}x_i$. Keep the constraints
\[
  0\le x_i\le1,\qquad x(V)=r,\qquad
  x(S)\le f(S),\quad x(S)\le g(S) \quad(S\subseteq V),
\]
where $f$ and $g$ are the row and column ranks from \cref{lem:bases}.
We will make random moves preserving the expectation of each coordinate.
Once a constraint is tight, every subsequent move preserves that equality.

\paragraph{Which coordinates can move together?}
Consider the row constraints. If $S$ and $T$ are tight, then
\[
 x(S)+x(T)=f(S)+f(T)
 \ge f(S\cup T)+f(S\cap T)
 \ge x(S\cup T)+x(S\cap T).
\]
The outside expressions agree. The first inequality is the dimension
formula, since the span of the common rows lies in the intersection of
the two spans. Thus unions and intersections of tight sets are tight.

Put two indices in the same block when they belong to exactly the same
tight row sets. Each block has integer mass. Indeed, for an index $i$,
let $U$ be the intersection of the tight sets containing $i$, and $W$ the
union of the tight sets omitting $i$. Both $V$ and $\varnothing$ are tight,
so these are defined. The block of $i$ is $U\setminus(U\cap W)$, of mass
$f(U)-f(U\cap W)$. Do the same for the column constraints.

\paragraph{A move that preserves all equalities.}
Suppose $s>0$ coordinates are fractional. Freeze the rest. Any block meeting
the fractional coordinates meets at least two of them, since its total mass
is an integer. On each side there are at most $s/2$ block sums to preserve.
At least one equation is redundant, since summing the equations on either
side gives the same total. We have fewer than $s$ independent equations in
$s$ unknowns, so some nonzero direction preserves all the block sums.
Every tight set is a union of blocks on its side, so its mass stays fixed.

Move as far as possible in either direction, obtaining endpoints
$x+\alpha v$ and $x-\beta v$. Both distances are positive by the slack in
the remaining finitely many constraints, and finite by the coordinate bounds.
Choose the first endpoint with probability $\beta/(\alpha+\beta)$ and the
second otherwise. This choice has mean $x$. Each endpoint makes a new
constraint tight, so the process terminates. At termination the $r$ indices
of mass one are independent on both sides. Their inclusion probabilities
are the original masses, as required.

%% file: coloring.tex
\section{Covering the graph by cliques}\label{sec:coloring}

Here we prove \cref{lem:color}. Keep $q=1-p$, $a=\log(1/p)$,
$d=nq$ and $x=\log d$ as in \cref{sec:dense}. We want cliques
of average size close to $2(x-\log x)/a$. When $q\ge x^{-10}$
we can find one such clique in every large set of vertices, adjusting
the size to the number of vertices left. For smaller $q$ we will
count whole partitions instead. The exponent ten just makes the
estimates in the two arguments overlap.

\subsection{Finding one clique}

For the classical fixed-density clique estimates see
Matula~\cite{Matula} and Bollob\'as and Erd\H{o}s~\cite{BE}.
We give the overlap calculation for the varying sizes and densities
we need here.

Fix a set of $m$ vertices and let $X$ count its cliques of size $t$,
where $2\le t\le m$. Put $\mu=\expect X$ and let $\bar\Delta$ be the
sum of the joint probabilities over ordered pairs of candidate cliques
sharing at least two vertices, including identical candidates.
Janson's inequality~\cite{Janson} in the form of
\cite[Theorem~2.14]{JLR} gives
\[
           \Pr(X=0)\le\exp\bigl(-\mu^2/(2\bar\Delta)\bigr).
\]
For two independent uniform $t$-sets the probability of an overlap
of size $j$ is at most $\binom tj(t/m)^j$. Indeed, specify $j$
vertices of the first set that must belong to the second. When the
overlap is exactly $j$, the two requirements share $\binom j2$ edges.
Dividing by the square of the mean therefore gives
\begin{equation}\label{eq:overlap}
  \frac{\bar\Delta}{\mu^2}
       \le\sum_{j=2}^t\binom tj(t/m)^j e^{a\binom j2}
       \le\sum_{j=2}^t
         \left(\frac{et^2 e^{a(j-1)/2}}{jm}\right)^j .
\end{equation}
This is the usual overlap estimate in the proof by successive removal
of independent sets from the complement. See also Wang and
Zeng~\cite[Section~5]{WZ} for its use in list coloring.

In both applications below $m=n^{1-o(1)}$, $t=n^{o(1)}$ and
$at=(2+o(1))\log n$. For $j\le t/4$ the base in
\eqref{eq:overlap} is at most $et^2 e^{at/8}/m=n^{-3/4+o(1)}$.
These terms sum to at most $n^{-3/2+o(1)}$. For $j>t/4$ the base
is at most
\begin{equation}\label{eq:large-overlap}
                 4et e^{a(t-1)/2}/m .
\end{equation}

\begin{lemma}\label{lem:oneclique}
Suppose $p\to0$ and $L=(\log n)/a\to\infty$.
For an absolute constant $B$, with high probability
$\omega(G)\ge\lfloor 2L-2(\log L)/a+1-B/a\rfloor$.
\end{lemma}
\begin{proof}
Set $m=n$ and $t=\lfloor 2L-2(\log L)/a+1-B/a\rfloor$
for a large absolute constant $B$. Then $t\sim 2L$ and
\eqref{eq:large-overlap} is at most $4e(t/L)e^{-B/2}<1/2$.
The sum for $j>t/4$ tends to zero. Thus $\bar\Delta/\mu^2=o(1)$
and with high probability there is a clique of size $t$.
The one inside the floor comes from $t-1$ in
\eqref{eq:large-overlap}.
\end{proof}

\subsection{Removing cliques one at a time}

Suppose $q\ge x^{-10}$. Then $x=\log n-O(\log x)$ and
$x^{-10}\le a=o(x)$. Put
\[
 T=\frac{2(x-\log x)}a,\qquad
 m_0=\left\lceil n/x^{24}\right\rceil,\qquad
 t(m)=\left\lfloor\frac{2}{a}\log\frac{mq}{8ex}-5\right\rfloor .
\]
For $m_0\le m\le n$, uniformly, $t=t(m)\sim T\to\infty$,
$t\le 2x/a\le 2x^{11}$ and $at\sim2\log n$. Now
\eqref{eq:large-overlap} is at most
\[
        \frac{4e}{m}\frac{2x}{a}\frac{mq}{8ex}e^{-3a}
                    \le e^{-3a}.
\]
Each term for $j>t/4$ is at most $e^{-3at/4}=n^{-3/2+o(1)}$.
Thus $\bar\Delta/\mu^2\le n^{-3/2+o(1)}$. Janson's inequality
gives a failure probability at most $\exp(-n^{3/2-o(1)})$ for
each set. Even after summing over all $2^n$ sets, with high
probability every set of $m\ge m_0$ vertices contains a $t(m)$-clique.

Remove such cliques until fewer than $m_0$ vertices remain, and put
each remaining vertex in a part of its own. Since $t(m)$ is
nondecreasing, a step from $m$ to $m-t(m)\ge m_0$ contributes
at least one to the sum of $1/t(j)$ over $m-t(m)<j\le m$. Allow
one more part for the last step. We get
\[
 \cov(G)\le 1+m_0+\sum_{j=m_0}^n\frac1{t(j)}
       \le \frac nT+O\left(\frac{n(1+1/a)}{T^2}\right).
\]
Indeed, $0\le T-t(j)\le6+2(\log(8e)+\log(n/j))/a$ and $t(j)\ge T/2$.
Sum the differences $1/t(j)-1/T$ using $\sum_{j=1}^n\log(n/j)\le n$.
Also $m_0=O(n/T^2)$ by the upper bound on $T$. Taking reciprocals
proves \cref{lem:color} in this range.

\subsection{Counting whole partitions}

Now suppose $q<x^{-10}$. We work in $H=\bar G=G(n,q)$.
A first attempt would be to count proper colorings and show that
the variance is small compared with the square of the mean. We
can afford a much larger variance. Even a small probability of
success will show that a typical graph can be colored after deleting
a few vertices. We will give those vertices new colors.

For the second moment we use overlaps of balanced colorings as in
Achlioptas and Naor~\cite{AN}. As in Heckel~\cite{Heckel}, we
follow a weak second moment estimate with a concentration argument.
The use of a maximum colorable subset goes back to Shamir and
Spencer~\cite{SS}.
See also Surya and Warnke~\cite[Lemma~5, arXiv version]{SW}.
For $1\ll d\ll\sqrt n$,
Coja-Oghlan, Isaev, Kang and Zakharov~\cite[Corollary~1.2 and
Section~2.7]{CIKZ} give much finer estimates.

\paragraph{Comparing two colorings.}
Put
\[
     K=\left\lceil\frac{na}{2(x-\log x-4)}\right\rceil
        \sim\frac{d}{2x}.
\]
Here $a\sim q$. Fix a list of $K$ sizes $t_i$ summing to $n$,
each $\lfloor n/K\rfloor$ or $\lceil n/K\rceil$. Let $X$ count
proper colorings with these labeled class sizes. Fix one partition
of these sizes, choose another uniformly, and let $N_{ij}$ count
vertices of color $i$ in the first and color $j$ in the second.
Then
\[
    \frac{\expect X^2}{(\expect X)^2}
       =\expect\exp\left(a\sum_{i,j}\binom{N_{ij}}2\right).
\]
Indeed, each pair in a common cell has to be absent in both
colorings, so its absence costs $p$ just once. By symmetry every
first partition gives the same average.

Give vertices independent uniform labels in $[K]$ for the second
partition. Conditioning on the prescribed sizes recovers its desired
law. These sizes maximize the multinomial probability, since moving
one vertex from a larger class to a smaller one increases this
probability whenever their sizes differ by at least two. There are
at most $(n+1)^K$ size lists, so conditioning costs a factor at most
$(n+1)^K$ in our upper bound. Its logarithm is $O(n/x^{10})$, since
\[
    q\log n=qx+q\log(1/q)=O(x^{-9})
\]
by monotonicity of $q\log(1/q)$ for small $q$. Without conditioning,
the rows of the overlap matrix are independent.

\paragraph{The contribution of one row.}
Write $t=t_i$ and $h=t/x^7$. Then $t\sim2x/q$ and $h\ge x^4$ for
large $n$. Cells of size at most $h$ contribute at most $aht/2
=O(t/x^6)$ to the exponent in this row. For prescribed labels
with specified counts $y_j>h$, the probability of these counts is at
most $\prod_j\binom{t}{y_j}K^{-y_j}$. To see this, choose disjoint
positions for the labels and upper bound the number of choices by
dropping disjointness.

Including the weight for a cell of size $y>h$ gives a factor at most
\[
 \binom ty K^{-y}e^{a\binom y2}\le e^{y g(y)},\qquad
 g(y)=1+\log(t/y)-\log K+a(y-1)/2.
\]
The function $g$ is convex on $[h,t]$, so it suffices to check its
endpoints. We have
\[
 \begin{aligned}
 g(h)&\le1+7\log x-\log K+O(x^{-6})<-1,\\
 g(t)&\le1-\log K+x-\log x-4\le\log 2-3<-1,
 \end{aligned}
\]
where $t-1\le n/K$ and $K\ge d/(2x)$. Summing over the labels of
large cells and their counts costs at most
\[
        \left(1+\sum_{j>h}e^{-j}\right)^K
                    \le\exp\bigl(O(Ke^{-h})\bigr).
\]
Since $K=O(e^x)$ and $h\ge x^4$, even the product of these factors
over all rows is $1+o(1)$. Including the small cells and conditioning
gives $\expect X^2/(\expect X)^2\le\exp(O(n/x^6))$.

\paragraph{Coloring the vertices left over.}
Let $Y$ be the minimum number of vertices whose deletion makes $H$
$K$-colorable. Group the independent edge indicators by the smaller
endpoint of the pair. Changing one block changes $Y$ by at most one,
since deleting that endpoint removes all differences. Cauchy--Schwarz
and the bounded differences inequality~\cite{McDBD} now give
\[
    e^{-O(n/x^6)}\le\Pr(X>0)\le\Pr(Y=0)
                      \le e^{-2(\expect Y)^2/n}.
\]
It follows that $\expect Y=O(n/x^3)$, so $Y\le n/x^2$ with high
probability by Markov's inequality.

Set $D=\lceil4d/x^2\rceil$. With high probability every nonempty
set of $s\le n/x^2$ vertices spans fewer than $Ds$ edges of $H$.
Indeed, choosing the vertices and then $Ds$ edges gives failure
probability at most
\[
 \sum_{1\le s\le n/x^2}
 \left[\frac{en}{s}\left(\frac{eds}{2Dn}\right)^D\right]^s
 \le\sum_{s\ge1}\left[e x^2(e/8)^D\right]^s=o(1).
\]
The first bracket is nondecreasing in $s$. Hence every nonempty
subset of the deleted vertices has a vertex of degree below $2D$
within that subset. Removing these vertices successively and coloring
in reverse order uses at most $2D$ new colors. Thus
\[
 \cov(G)=\chi(H)\le K+2D
    =\frac{na}{2(x-\log x-4)}\bigl(1+O(1/x)\bigr).
\]
This gives $a\,n/\cov(G)\ge2x-2\log x-O(1)$ and completes the
proof of \cref{lem:color}.